\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[margin=1in,top=.945in,bottom=.945in]{geometry}
\usepackage[hidelinks]{hyperref}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\one}{\mathbf 1}
\newcommand{\E}{\mathbb E}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\D}{\mathcal D}
\newcommand{\bp}{\widehat P}
\newcommand{\eps}{\varepsilon}
\newcommand{\old}{\cite{O}}
\newcommand{\ot}[1]{\cite[#1]{O}}
\newcommand{\VertSet}{\mathcal V}
\newcommand{\pairmat}{\mathcal U}
\newcommand{\sw}{\mathsf L}
\newcommand{\cost}{K_{\rm bit}}
\newcommand{\ord}{C_{\rm ord}}
\title{A polynomial order threshold for deterministic constructions\\
of nonbipartite Ramanujan graphs}
\author{Zhiqiang Xu}
\date{}
\begin{document}
\maketitle
\begin{abstract}
The fixed-degree construction of OpenAI gives nonbipartite Ramanujan
graphs of every sufficiently large even order. Both the starting
order and the exponent in the running time may depend on the degree.
By tracking the degree in the pairing estimates we obtain a
single deterministic algorithm with absolute exponents
$\ord$ and $\cost$. For $d\ge3$,
$nd$ even and $n\ge d^{\ord}$, it constructs a simple $d$-regular
graph of order $n$ in $O(n^{\cost})$ bit operations. All nonconstant
adjacency eigenvalues lie strictly between $-2\sqrt{d-1}$ and
$2\sqrt{d-1}$. The proof does not give numerical values for the exponents.
We control the accumulation of degree-dependent factors in a high
moment of the initial pairing and in the row estimates for the last
matching. We also prove a deterministic spectral repair theorem that
allows one vertex to be added when the degree is even. This gives
odd orders using only even-order inputs to the repair step.
\end{abstract}

\section{Introduction}

Call a pair of integers $(d,n)$ admissible if $3\le d<n$ and
$nd$ is even. Write $q=d-1$ and $s=2\sqrt q$. For a simple undirected
$d$-regular graph $G$ on $n$ vertices let $A_G$ be its adjacency
matrix. Our goal is
\begin{equation}\label{goal}
                \|A_G|_{\one^\perp}\|<s .
\end{equation}
Here $\one$ is the all-ones column in the ambient space,
$\one^\perp$ is its Euclidean orthogonal complement, and the norm
is the Euclidean operator norm. A disconnected regular graph has a
nonconstant eigenvector at $d$, and a bipartite regular graph has
an eigenvector at $-d$. Since $s<d$, \eqref{goal} implies connectedness
and nonbipartiteness. We call \eqref{goal} the strict Ramanujan bound.

\paragraph{Previous work.}
Marcus, Spielman and Srivastava \cite{MSS} constructed infinite
families of bipartite Ramanujan graphs in every degree at least
three. For these graphs the spectral test excludes both $d$ and $-d$.
Xu \cite{Xu} gave a deterministic polynomial-time signing algorithm
for a prescribed simple bipartite graph of maximum degree at most
$\Delta$, where $\Delta\ge3$ is an integer. The algorithm replaces
the two adjacency entries of each edge by a common sign so that
the resulting matrix has norm strictly below $2\sqrt{\Delta-1}$.
In the corresponding two-lift, a positive edge joins equal sheet
indices and a negative edge joins opposite ones. On vectors constant
on each fibre the adjacency action is the old adjacency action.
On vectors with opposite values on the two points of each fibre
it is the signed adjacency action. Thus the algorithm controls
the new eigenvalues, while each lift doubles the order and
preserves bipartiteness.

For a prescribed order, Alon \cite[Theorem 1.3]{Alon} gave an
explicit construction with bound $s+\varepsilon$ for fixed $d$
and $\varepsilon>0$ at all sufficiently large admissible orders.
Huang, McKenzie and Yau \cite[Corollary 1.3]{HMY} proved that the
probability of the two-sided Ramanujan bound for a uniformly
random simple regular graph has a positive limit at fixed degree.
The pairing construction of \ot{Theorem 1.1} achieves \eqref{goal}
deterministically for fixed $d$ at all sufficiently large even
orders. Its threshold and the exponent in its bit bound may depend
on $d$.

\paragraph{The question of uniformity.}
A small loss in a single step can change the final exponent.
For instance, let $1\le c(d)\le\sqrt n$. Summing
$x/2\le\log(1+x)\le x$ for $x=c(d)/j$ gives
\[
 \log\prod_{j=\lceil\sqrt n\rceil}^{n}(1+c(d)/j)
      \asymp c(d)\log n .
\]
Here $\asymp$ denotes two-sided bounds up to positive absolute
constants. We bound the relevant coefficients before selecting the moment
orders and the lengths of the pairing stages. In addition, we
allow an odd order whenever parity permits. The output is
constructed from the degree and order, with no prescribed covering map.

\begin{theorem}\label{main}
Using the pairing estimates of \ot{Sections 4--7} in the forms
derived below, one can choose absolute integers $\ord,\cost\ge2$
and a single deterministic algorithm
which, on every admissible input with $n\ge d^{\ord}$, outputs
the full adjacency list of a simple $d$-regular graph of order $n$
satisfying \eqref{goal}. Its bit cost is $O(n^{\cost})$ with an
absolute implied constant.
\end{theorem}

\paragraph{Dependence on earlier estimates.}
All locators in \old\ refer to the public manuscript of
23 September 2026. We use its fixed-degree results at even orders
in Proposition~\ref{fixed}. For increasing degrees we use the
path calculations in \ot{Section 4}, the finite expansions and
endpoint estimates in \ot{Sections 5 and 6}, and the compression
method in \ot{Section 7}. Lemmas~\ref{paths}, \ref{local},
\ref{low} and~\ref{moment} treat the initial pairing.
Propositions~\ref{cleanup} and~\ref{boundaryprop} handle the
two remaining stages, using Lemma~\ref{smooth} for the reference.
The fixed-degree conclusions of
\ot{Propositions 5.1, 6.1 and 7.1} alone do not imply a uniform
estimate. In particular, the one-step estimates must be applied
before absorbing powers of $d$ into constants.
Proposition~\ref{repair} proves the final repair directly from
its spectral hypotheses.

\subsection{Proof of the main theorem}

Call a program successful on $(d,n)$ if it produces the required
adjacency list satisfying \eqref{goal}. We separate the two
quantifiers in Theorem~\ref{main}.

\begin{proposition}[Fixed degree]\label{fixed}
For each fixed $d\ge3$ there is a deterministic program successful
in polynomial time on all sufficiently large admissible orders.
The exponent here may depend on $d$.
\end{proposition}

\begin{proposition}[Increasing degrees]\label{inc}
There is one deterministic program and an absolute integer $b_{\rm time}$
such that, along every sequence of admissible pairs with
\begin{equation}\label{slow}
                    d\to\infty,\qquad \log d=o(\log n),
\end{equation}
the program eventually succeeds in at most $n^{b_{\rm time}}$ bit
operations.
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{main} from the two propositions]
There must be integers $D_0,C_0\ge2$ such that the program of
Proposition~\ref{inc} meets its guarantee whenever $d\ge D_0$ and
$n\ge d^{C_0}$ on admissible inputs. Otherwise for each $j\ge3$
choose a failure or timeout with $d_j\ge j$ and $n_j\ge d_j^j$.
These choices satisfy \eqref{slow}, a contradiction.
For the finitely many degrees below $D_0$ use
Proposition~\ref{fixed}. Increase the order exponent to cover their
thresholds and take a common upper bound on the time exponents.
Branching on the degree gives a single program.

We can specify an algorithm without knowing $D_0,C_0$ or the
small-degree programs. Fix a universal Turing machine and simulate
every binary program of length at most $\lfloor\log_2 n\rfloor$
on $(d,n)$ with successive time limits $1,2,4,\ldots$. Check
that each proposed list describes a simple undirected $d$-regular
graph of the required order. Accept it only when
\begin{equation}\label{check}
                 n(4qI-A_G^2)+d^2\one\one^\top\succ0 .
\end{equation}
The matrix acts by $4nq$ on constants and tests exactly \eqref{goal}
on $\one^\perp$. Here $I$ denotes the identity and $\succ0$ denotes
positive definiteness. Test the signs of the leading principal
minors by fraction-free elimination \cite{Bareiss}. The entries
have polynomial magnitude, so Hadamard's determinant bound gives
polynomial bit lengths. There are fewer than $2n$ descriptions.
Simulating a bounded number of steps costs polynomial time in
the step limit and description length, for instance by scanning a
finite tape record at each step. Increasing $\ord$ makes the successful
program fit for every promised input. The doubling search therefore
has a polynomial bit bound with an absolute exponent $\cost$.
\end{proof}

\paragraph{Proof strategy for Proposition~\ref{inc}.}
We pair the incident half-edges in three stages. In the first stage
we control two resolvents and their truncated path sums. A short
cleanup then leaves one unpaired half-edge at each of a set of
well-separated vertices. Finally we complete a matching of these
half-edges while comparing the resolvents to one reference
matrix updated along the matching. This gives a spectral bound just
outside the desired interval. The comparison also controls the
mass of the eigenvectors near both endpoints. That additional
information allows a set of switches to move the spectrum strictly
inside the interval. Section~\ref{assembly} verifies that the
choices give a single program with a uniform bit bound.

For the increasing-degree argument fix an arbitrary sequence
\eqref{slow}. Upper factors $n^{o(1)}$ are at most $n^\delta$
eventually for each fixed $\delta>0$. This includes fixed powers
of $d$, of $\log n$ and of $\exp((\log\log n)^2)$.
We call an error power-small, or say that it has a power saving,
if it admits a bound $n^{-\delta+o(1)}$ for some
absolute $\delta>0$. Multiplying a power saving by $n^{o(1)}$
preserves a power saving. A product of factors
$1+n^{o(1)}/\ell$ over a long interval need not be polynomial.
The coefficients of these products require separate estimates.

\section{Pairing and spectral parameters}\label{setup}

\subsection{Fixed degrees and parity}

\begin{proof}[Proof of Proposition~\ref{fixed}]
For even $n$ use \ot{Theorem 1.1}. If the required order is odd,
then $d$ is even. Run the construction in \old\ at order $n-1$
and stop just before its final switches. We claim that this is a
valid input for the one-vertex extension in
Proposition~\ref{repair}. That extension gives the desired graph
of order $n$ in polynomial time.

To verify the claim, use the scales of the \emph{old} order $n-1$.
The initial pairing, cleanup and final matching are supplied by
\ot{Propositions 5.1, 6.1 and 7.1}. The resulting confinement
and resolvent comparison, together with the derivative bound
verified just after \ot{Lemma 8.1}, give the local spectral mass
bound of that lemma. The three path and reference properties
listed in \ot{Lemma 8.2} hold at the separation stop and at
completion by \ot{Lemmas 4.2--4.4 and Proposition 7.1}.
Consequently \ot{Lemma 8.2} gives the bulk and endpoint bounds
of Lemma~\ref{mass} below, with constants depending on this
fixed degree. The bit bound for the construction through that
point is \ot{Proposition 9.1}. This argument uses only even
orders in the cited pairing construction.
\end{proof}

\subsection{Conventions}
In the estimates through Section~\ref{boundary} we assume
\eqref{slow} and take the starting order even. The
vertex set is $\VertSet=\{1,\ldots,n\}$. All vector spaces are real
unless explicitly complexified. A coordinate column is written $e_i$
in the space specified by its index. We use $\Tr$ for trace,
$\|\cdot\|_F$ for Frobenius norm, and $\E$ for expectation over
the indicated choice, conditional on the current state for a single
step. A prime on a state variable denotes its value after a step,
and $\Delta$ applied to it denotes the new value minus the old one.
Symbols $C$ and $\delta$ in estimates denote positive constants
which may change between inequalities. Fixed moment orders may
affect such constants unless independence is specified.
All bounds with $o(1)$ in the exponent are uniform over the
indicated labels, parameters and histories obeying the current
bounds along the chosen sequence. We write $I$
for an identity of the dimension indicated by its action, and
$\preceq$ for the order of symmetric matrices given by positive
semidefinite differences.
The indicator of an event $B_0$ is $\mathbf 1_{\{B_0\}}$.
For a matrix $X$ we write $|X|=(X^\top X)^{1/2}$.

\subsection{One exposure}

At a vertex we label the $d$ available incidences from $1$ to
$d$ and call them stubs. Exposing a pair of stubs joins their
vertices by an edge. Write $S$ for the
unresolved stubs, $\ell=|S|>0$ and $\operatorname{vert}(x)$ for the vertex of a
stub $x$. Let $C_S$ have column $e_{\operatorname{vert}(x)}$ at $x\in S$. Set
\[
 t_S=C_S\one,\quad \Pi_\ell=I-\one\one^\top/\ell,\quad
 \Xi=C_S\Pi_\ell,\quad \xi_x=\Xi e_x,\quad \D=\Xi\Xi^\top .
\]
For the adjacency matrix $A$ of the already exposed edges, put
$A_e=A+t_St_S^\top/\ell$. At completion take $A_e=A_G$ and $\D=0$.
For a sign $\sigma\in\{-1,1\}$ and $0<h<1/\sqrt q$ define
\[
 z(h)=h^{-1}+qh,\quad \alpha=1-qh^2,\quad m_h=h/(1-h^2),
 \qquad M=z(h)I-\sigma A_e-h\D,\qquad W=M^{-1}/m_h .
\]
We call $M$ the precision and use it on $\one^\perp$.
The identity $A_e\one=d\one$ follows by counting exposed and
unresolved stubs, and $\D\one=0$. We take the inverse on this
subspace when it exists, extending operators there by zero on
constants. We often suppress $\sigma$ and $h$ in the notation.
The output labels are vertices and unresolved stubs, regarded as
disjoint sets. The vector $f_i$ of a vertex is the projection of
$e_i$ onto $\one^\perp$, and $f_x=\xi_x$ for a stub.
For a vertex operator $E$ write $E_{ij}=f_i^\top E f_j$
and use the same convention for other vertex operators.

The path expansion of \ot{Lemma 4.1} has coefficients
\[
 N_0=I,\quad N_1=A_e,\quad N_2=A_e^2-dI+\D,\quad
 N_j=A_eN_{j-1}-(qI-\D)N_{j-2}\quad(j\ge3).
\]
Multiplying the series $\sum_{j\ge0}(\sigma h)^jN_j$ by
$I-\sigma h A_e+h^2(qI-\D)$ gives $(1-h^2)I$, so it is the
formal expansion of $W$ on $\one^\perp$.

On the full set of stubs let $C_{\rm all}$ be the vertex
incidence matrix and let $P_{\rm all}$ exchange the members
of each exposed pair and average the remaining coordinates
over $S$. A traversal using the averaging block is called
virtual. A walk using only exposed pairs is actual.
After each traversal the stub of arrival is forbidden for the
next departure. The weight of a walk is the product of its
transition probabilities for the traversals, counting each
permitted departure with weight one. For $j\ge1$ the matrix
of total weights is
\[
 C_{\rm all}P_{\rm all}
 \big((C_{\rm all}^\top C_{\rm all}-I)P_{\rm all}\big)^{j-1}
 C_{\rm all}^\top .
\]
It is $N_j$. Indeed $C_{\rm all}P_{\rm all}C_{\rm all}^\top=A_e$,
$C_{\rm all}P_{\rm all}^2 C_{\rm all}^\top=dI-\D$ and
$P_{\rm all}^3=P_{\rm all}$. Expanding the first parenthesis
once gives $N_2$ and twice gives the recurrence for $j\ge3$.
The row sum at length $j\ge1$ is $dq^{j-1}$.

Until the end of cleanup let $P=\sum_{0\le j<L}(\sigma h)^jN_j$
on $\one^\perp$, where $L$ is chosen below, and put $E=W-P$.

For an ordered pair $u,v$ of distinct unresolved stubs with $\ell>2$,
let $\pairmat=[\xi_u,\xi_v]$, let $F$ exchange two coordinates,
and put $B=I+\one\one^\top/(\ell-2)$ of order two. Then
\begin{equation}\label{exposure}
 H_0=-\sigma hFB,\qquad H=(H_0^{-1}+\pairmat^\top W\pairmat-B^{-1})^{-1},
 \qquad W'=W-W\pairmat H\pairmat^\top W .
\end{equation}
To check this, substitute $t_S-e_{\operatorname{vert}(u)}-e_{\operatorname{vert}(v)}$ and
$\ell-2$ in $\D=\operatorname{diag}(t_S)-t_St_S^\top/\ell$
and in $A_e$, adding the new edge to $A$. This gives
\[
 \D'=\D-\pairmat B\pairmat^\top,\qquad
 A_e'=A_e+\pairmat FB\pairmat^\top,\qquad
 M'=M+\pairmat K_{\rm pair}\pairmat^\top,\quad
 K_{\rm pair}=(hI-\sigma F)B .
\]
Since $(m_h K_{\rm pair})^{-1}+B^{-1}=H_0^{-1}$,
the last identity yields \eqref{exposure} by direct multiplication.
In particular a positive precision stays positive when
$\|\pairmat^\top W\pairmat-B^{-1}\|=o(1)$.
Indeed $H_0^{-1}$ has one eigenvalue of each sign and least
singular value $(1-2/\ell)/h$. Hence the perturbation in
$H^{-1}$ preserves its inertia, the counts of positive, negative
and zero eigenvalues. The same inertia holds for $K_{\rm pair}$.
Eliminating either diagonal block of
$\left(\begin{smallmatrix}M&\pairmat\\
\pairmat^\top&-K_{\rm pair}^{-1}\end{smallmatrix}\right)$
by congruence gives the claim, since the two Schur complements
are $-m_hH^{-1}$ and $M'$.

At degrees below $L$ the update of $P$ follows from
\eqref{exposure} by replacing $W$ by $P$ on the right and
retaining only these degrees. Indeed $H$ expands as
$H_0\sum_{j\ge0}[-(\pairmat^\top W\pairmat-B^{-1})H_0]^j$
and $H_0$ has positive degree in $h$.

\subsection{Scales and choice of the next pair}

Set $a=10^{-4}$, $e=n^{-2/3+a}$ and $R=\log_q n$.
Take the nearest even $\ell_0$ to $n^{2/3+.15a}$, and set
\[
 b=\lceil n^{1/3+.345a}\rceil,\qquad \ell_1=\ell_0+2b,
 \qquad J=\lfloor .9R\rfloor .
\]
Round the three lengths $L=(2/3-.43a)R$, $R_0=.04aR$ and $g_0=.002aR$ to
integers, breaking all rounding ties downward. In \eqref{slow},
$R\to\infty$. In particular,
\begin{equation}\label{radii}
 \frac{q^{L/2}}{\sqrt{\ell_0}}=n^{-.29a+o(1)},\quad
 q^{R_0}=n^{.04a+o(1)},\qquad q^{g_0}=n^{.002a+o(1)} .
\end{equation}
All ratios of the positive radii have finite positive limits.
For the primary grid put $t=\sqrt q\,h$ and start with
the target $1-t_*^{\rm tar}=q^{-1/4}\sqrt e/10$. Double $1-t$ up to the last
value at most $1/4$. Use rational $h$ within $n^{-20}$ of
the indicated values. Since $z(h)-s=\sqrt q(1-t)^2/t$,
the closest gap is asymptotic to $e/100$, the largest is bounded
below absolutely and successive ratios lie in a fixed compact
subinterval of $(1,\infty)$. Write $h_*$ for the closest primary
after rounding, put $t_*=\sqrt q\,h_*$ and set $\alpha_*=1-qh_*^2$. Then
\begin{equation}\label{alpha}
 \alpha_* = n^{-1/3+a/2+o(1)},\qquad
 \alpha_*\sqrt{\ell_0}=n^{.575a+o(1)},\qquad
 h^{-1}=O(\sqrt q)=n^{o(1)}.
\end{equation}
At every primary add one
point immediately below it at rational distance asymptotic to $n^{-.16a}\alpha$
and at $h_*$ also add
$\lceil 10/(.03a)\rceil$ points below it with a common rational
step asymptotic to $n^{-.03a}\alpha_*$. In the $t$ variable these spacings acquire
only a factor $\sqrt q$.
Both signs are tracked at each point. After separation only the
primary parameters remain.

\paragraph{Discounted choice.}
The following rule is the device from \ot{Lemmas 3.1 and 3.2}
used throughout. At the start of each phase assign each
nonnegative statistic $Z$ a fixed positive weight and discount
one. The candidate law is the probability law on available pairs
specified for that phase. Before selecting a pair, divide the
discount by $\max(1,\E Z'/Z)$ for each positive statistic. Add
one to a normalized statistic whenever it could vanish while
its label is alive. A label that dies
contributes zero thereafter. Choose a pair minimizing the weighted
sum of the next discounted statistics, with ties broken in a fixed
order. The conditional mean of this sum is at most the current sum.
If $\E Z'\le(1+c_\ell)Z$ with $c_\ell\ge0$, its inverse discount
is bounded by $\exp(\sum c_\ell)$. An entire aggregate
statistic has weight one. Each of $m$ individual labels in a
family has weight $1/m$, with $m$ fixed at the start of the
phase. With the normalizations below the initial weighted total
is at most $n^{o(1)}$. A surviving individual statistic is
therefore at most $m n^{o(1)}\exp(\sum c_\ell)$. This estimate
also applies if the bounds $c_\ell$ depend on the prefix and
the sum is bounded along each allowed history.

For clarity, let $X$ be a scalar with upper threshold $A_0$ and
use $1+((X-A_0)_+/b_0)^p$ for an even integer $p\ge2$, where
$y_+=\max(y,0)$ and $b_0>0$. On ordinary transitions suppose the
increment of $X-A_0$ has magnitude at most $b_0$, conditional mean
at most $\mu_\ell\ge0$ and conditional second moment at most
$\nu_\ell$. The derivative of $y\mapsto y_+^p$ is Lipschitz
within one unit of $y$ with constant at most $C_p(1+y_+^p)$.
Taylor's inequality therefore gives
$c_\ell\le C_p(\mu_\ell/b_0+\nu_\ell/b_0^2)$
provided exceptional transitions never increase the statistic.
The same rule applied to $-X$ controls a lower threshold.
The ordinary estimates can be conditioned on survival and on
the choice being ordinary. Death gives zero, and when there
are no ordinary choices only the exceptional bound is needed.
If the maximal jump divided by $b_0$, $\sum\mu_\ell/b_0$ and
$\sum\nu_\ell/b_0^2$ are power-small, first reduce $b_0$ by
a sufficiently small fixed power of $n$. Then choose $p$
so large that this reduction absorbs $m^{1/p}n^{o(1)}$ for
a polynomial-size family. For an aggregate square $1+(X/b_0)^2$
one can directly expand the square. An absolute mean bound
$\mu_\ell$ and a second moment bound $\nu_\ell$ give multiplier
at most $1+\mu_\ell/b_0+\nu_\ell/b_0^2$ by
$2|X|/b_0\le1+(X/b_0)^2$. A linear drift proportional to $X$
need only be charged through its positive coefficient.

Every induction below estimates candidate transitions from a
prefix on which the current bounds hold. The estimates bound
the inverse discounts through the next choice. Extraction from
the minimizing sum then proves the bounds at that choice. No
bound on a future selected state is assumed.

\section{Path estimates up to separation}\label{pathssec}

The initial pairing runs from $dn$ to $\ell_1$ stubs. Its candidate
law is uniform over ordered distinct pairs whose vertices are at
distance greater than $g_0$ in the exposed graph. Distances between
components are infinite. At $\ell_1$ mark a stub as bad in either
of two cases. An actual nonbacktracking walk of length between
one and $R_0$ returns to its vertex, or another unresolved stub is
at distance at most $R_0$ from it. This includes distance zero. All other stubs at
that time are called clean. Cleanup resolves the bad stubs as first
endpoints in a fixed order, then takes arbitrary remaining first
endpoints. Partners are uniform among other surviving initially
clean stubs. These laws are used only for computing the discounts.
For later use let $D_g=4d^2q^{g_0}$. There are at most $D_g$
forbidden partners per stub, by the bound
$1+d\sum_{j=0}^{g_0-1}q^j$ on the size of a ball.

Extend $\operatorname{vert}$ to vertex labels by $\operatorname{vert}(i)=i$. Write
$a_j(y,z)$ for the number of actual nonbacktracking walks of length
$j$ from vertex $y$ to vertex $z$, counting the empty walk.
We use the following majorants here and in the exposure estimates.
For a sufficiently large absolute constant $C$, stub labels $x,y$
and a formal variable $w$, put
\begin{align*}
 U_\ell(w)&=\frac{Cd^2}{\ell}
      \left(1+\sum_{1\le j<L}j q^j w^j\right),\\
 \mathcal A_{ix}(w)&=U_\ell(w)+
    \sum_{0\le j<L} a_j(\operatorname{vert}(i),\operatorname{vert}(x))w^j,\\
 \mathcal J_x(w)&=\mathcal A_{xx}(w)-1,\qquad
 \mathcal C_{xy}(w)=\mathcal A_{xy}(w)+1/\ell .
\end{align*}
Omission of the argument means evaluation at $h$. A coefficientwise
majorant bounds the absolute value of each coefficient by the
corresponding coefficient of a nonnegative series.

\begin{lemma}[Path estimates]\label{paths}
There are structural statistics which, under the joint choice
rule, keep the girth greater than $g_0$ and leave fewer than $b$
bad stubs at $\ell_1$. Cleanup ends with at most one stub at each
vertex and no nonempty actual nonbacktracking walk of length at most $R_0$
between remaining vertices, including returns. Throughout the
two stages, for a tracked parameter with positive precisions
for both signs, put $p_i(x)=f_i^\top P\xi_x$. Then
\begin{align}
 \max_{i,x}|p_i(x)|&\le1+o(1),&
 \max_i\sum_{x\in S}|p_i(x)|^2&\le O(d),\label{rowp}\\
 \max_{x\in S}\sum_{i\in X}|p_i(x)|^k&\le
 \begin{cases}O_k(1)&X=\VertSet,\\ O_k(d)&X=S,\end{cases}
 && k\ge3\text{ fixed}.\label{colp}
\end{align}
For $k=2$ the column bounds may be multiplied by $(1+L)^6$.
Here $\VertSet$ and $S$ index the two families of output vectors.
For every output $i$, $\mathcal A_{ix}(w)$ majorizes $p_i(x)$
coefficientwise in $h$. For distinct $x,y$, $\mathcal J_x(w)$ and
$\mathcal C_{xy}(w)$ majorize the diagonal and off-diagonal
entries of $\Xi^\top P\Xi-\Pi_\ell$. Moreover,
\begin{align}
 \max_i\sum_{x\in S}\mathcal A_{ix}^2&=O(d),&
 \max_i\sum_{x\in S}\mathcal A_{ix}&\le n^{o(1)}q^{L/2},
 \label{e:pathrows}\\
 \sum_{x\in S}\mathcal J_x^2&\le n^{o(1)},&
 \sum_{x\in S}\mathcal J_x&\le n^{o(1)}q^{L/2}.
 \label{e:returns}
\end{align}
Over all vertices, including those with no remaining stubs, we have
\begin{equation}\label{e:allreturns}
 \sum_{y\in\VertSet}a_j(y,y)\le n^{o(1)}q^j\quad(1\le j<L),
 \qquad
 \sum_{y\in\VertSet}\left(\sum_{1\le j<L}q^{-j/2}a_j(y,y)\right)^2
 \le n^{o(1)} .
\end{equation}
On allowed pairs $\mathcal J_u+\mathcal J_v+\mathcal C_{uv}$
has a power saving. For
$H_P=(H_0^{-1}+\pairmat^\top P\pairmat-B^{-1})^{-1}$,
the sum of the absolute coefficients of $P\pairmat H_P\pairmat^\top P$
of degrees $j\ge L$, weighted by $h^j$, is at most
$n^{.30a}/\sqrt{\ell_0}$ in each entry on the old labels.
\end{lemma}
\begin{proof}
Two counts suffice. We control connected patterns with few
cycles to bound the number of routes between prescribed endpoints.
We also count short paths whose endpoint stubs survive. Together
these bounds give separation. We then estimate the rows by
pairing walks with a common last segment and the columns by a
coefficient bound for the resolvent.

\paragraph{Counts and separation.}
A core here is a connected multigraph of minimum degree at least
two. For one with $u$
edges and $v$ vertices, use the cycle rank $r=u-v+1$. Consider
$r\le20$ and $u\le20J$. Count injective vertex assignments with
distinct stubs for the incidences at each vertex. Give an assignment
incompatible with the partial pairing weight zero. With $p$ demanded
pairs still pending its unrestricted completion probability is
$\prod_{i=1}^p(\ell-2i+1)^{-1}$. For each coloring count
assignments whose image vertices have distinct colors, and sum over
a family such that every $v$-set receives distinct colors in
at least one coloring, as
in \ot{Lemma 4.2}. Consequently each embedding contributes at least once.
Divide the resulting sum by
$n^{1-r}q^u$. The stub factor at the initial state is bounded by
\[
 d^{-u}\prod_{x}(d)_{\deg(x)}
       \le d^{v-u}q^{2u-v}\le q^u ,
\]
where $(y)_k=y(y-1)\cdots(y-k+1)$, with $(y)_0=1$.
At the empty pairing the probability denominator differs from $(dn)^u$ by a relative
$O(u^2/(dn))$. The color family has size $n^{o(1)}$ since
$v\le20J=o(\log n)$, by \cite[Section 4.4, Theorem 3(iii)]{NSS}.
There are $n^{o(1)}$ core shapes by suppressing degree-two
vertices and recording the subdivision lengths, treating a cycle
separately.

Conditioning on a successful completion deletes at most $2p$
distinguished stubs from the ordinary choice. As in
\ot{Lemma 4.2}, the acceptance probability can increase by at
most $O(pD_g/\ell^2)$. Indeed a demanded hit has probability
$2p/\ell$ and can save at most the ordinary rejection probability
$O(D_g/\ell)$. Otherwise the two stubs come from the complement
of the $2p$ distinguished stubs. This removes at most $4pD_g$
forbidden ordered pairs, and the denominator for the rejection
probability decreases. Dividing the conditional acceptance
probability by the unconditional one bounds the expected ratio
of completion weights by $1+O(pD_g/\ell^2)$.

At the start of cleanup replace each completion weight by that
weight times $(1+C b/\ell_0)^p$ with a sufficiently large
absolute constant $C$. This change costs $1+o(1)$ initially.
If the prescribed first stub is demanded, its unique partner
must be selected. The ratio of the old unrestricted partner
count to the eligible count is at most $1+O(b/\ell_0)$,
and the exponent $p$ in the extra factor decreases by one on
a hit. Otherwise ignoring all incompatibilities increases the
weight by at most $(\ell-1)/(\ell-2p-1)=1+O(p/\ell_0)$.
The sums of the
logarithmic costs are $O(JD_g/\ell_1+Jb/\ell_0)=o(1)$.

For proximity, count simple paths of lengths zero through $R_0$
with two distinct endpoint stubs, called flags, required to
survive to $\ell_1$. Both flags must differ from every stub used
by the path, also on edges that are still pending. Use the same
sum over colorings and injective vertex assignments as for
cores. For $p$ pending pairs use the weight
\[
 (1+C D_g/\ell_1)^p
 \frac{(\ell_1)_2\,2^p((\ell-\ell_1)/2)_p}{(\ell)_{2+2p}} .
\]
Use zero weight if the assignment or the requirement on the flags
has already failed. The fraction counts placements of the prescribed pairs and the
two flags in a uniform ordering of the stubs. A hit removes one
inflation factor and a non-hit costs $1+O((p+1)D_g/\ell^2)$
by the same deletion estimate. More precisely, conditional on the required event, the first
pair is either one of the demanded pairs or a uniform pair
outside the demanded and flagged stubs. In the former case
the inflation pays for the full reciprocal of the acceptance
probability. In the latter the preceding deletion estimate
applies to $2p+2$ distinguished stubs. The initial sum is at most
$n^{o(1)}q^{R_0}(1+\ell_1^2/n)$ by the path count with two
additional stub choices and survival probability $O((\ell_1/(dn))^2)$.
Use $q^{R_0}(1+\ell_1^2/n)$ as the normalization. A return walk
has a core with at least one cycle. The diagram count below thus
gives at most $n^{o(1)}q^{R_0}$ stubs with short returns. Together
the two bounds give
\[
 n^{o(1)}q^{R_0}(1+\ell_1^2/n)
       =n^{1/3+.34a+o(1)}=o(b)\quad\text{bad stubs.}
\]
A surviving clean stub cannot reach a new cleanup edge in $R_0$
steps, since reaching the first such edge would already reach
another initially unresolved vertex. This proves availability,
the girth assertion and the stated separation.

\paragraph{Multiplicity and row sums.}
The resulting core bound is $n^{1-r+o(1)}q^u$ for
$r\le20$, $u\le20J$. At rank 20 it is less than one, so every
connected diagram with at most $20J$ edges has rank below 20.
Indeed one can keep a spanning tree and twenty further edges,
then prune leaves. Restoring trees with a bounded number of leaves
costs at most $q$ per edge apart from boundedly many factors $d$.
Suppression of degree-two vertices gives only a bounded number
of branch vertices. The ratio $20J/g_0$ stays bounded, so the
number of visits to each such vertex by a walk is bounded. Its
degree in the diagram is bounded by the rank and the number of
leaves. The walk multiplicity for fixed endpoints and length
is bounded absolutely as in the argument preceding \ot{Lemma 4.3}.
Each edge-adding walk after the first increases rank and
$21L<20J$. The same argument applies to families of cycle-containing
diagrams of length at most $J$ rooted at their only possible leaf.
For any fixed number of constituent walks, suppress degree-two
chains after marking the roots and endpoints. The resulting
multigraph has bounded size. Chain lengths and marked positions
cost $(1+J)^{O(1)}$, and the visit bound controls route choices.

To see the multiplicity bound explicitly, build a union of walks
between the same endpoints, retaining a new walk only if it adds
an edge. After the first walk, any added part contains either
a new path joining two vertices in the union or a new cycle,
since an internal leaf would force a reversal. Each addition
therefore increases the rank. Twenty-one retained walks would
violate the rank bound. The resulting union has a bounded
number of branching vertices, each visited a bounded number
of times by any one walk. Starting with the first edge, a
walk is forced between such visits. The same proof works with
one fixed root and the other endpoint unmarked for diagrams
whose only possible leaf is that root. Each added diagram still
increases the rank, and twenty diagrams of length at most $J$
would already have rank at least twenty.

A nonempty actual return contains a cycle, so its count summed
over roots is at most $n^{o(1)}q^j$ at length $j<L$. For the
second part of \eqref{e:allreturns}, superpose two returns
at one root, of lengths $j,k<L$. At rank at least two the weighted
sum is at most $n^{-1+o(1)}q^{(j+k)/2}=o(1)$ by a power. At
rank one the union is a cycle with a possibly empty path from the
root to the cycle. Both walks traverse all its edges, so there
are at most $\min(j,k)$ distinct edges. This gives a weighted
sum $n^{o(1)}$, as in \ot{Lemma 4.3}. Summing over lengths
proves \eqref{e:allreturns}.

\paragraph{Majorants and row sums.}
For walks involving a virtual step, mark its position, count the
prefix forward and the suffix backward, and pay $1/\ell$ for
the landing stub. Ignoring compatibility at the marked step,
these two counts are at most $dq^{j_1}$ and $dq^{j_2}$,
where $j_1+j_2=j-1$. Reversal preserves the weight of a walk.
Projecting a vertex coordinate contributes at most
$dq^{j-1}/n$ at positive length $j$. Averaging against the stub
population contributes at most $d^2q^{j-1}/\ell$, by the full
row sum and at most $d$ copies per vertex. At length zero the
centering errors are $O(d/\ell+1/n)$. This proves the majorant
claims. In particular \eqref{e:returns} follows from
\eqref{e:allreturns}, since $U_\ell(h)\le n^{o(1)}q^{L/2}/\ell$,
$q^L/\ell\le n^{-.58a+o(1)}$ and each vertex has at most $d$
stubs. Counting $dq^{j-1}$ walks at length $j\ge1$ and using the
same multiplicity gives the first-power bound in \eqref{e:pathrows}.

For the row-square calculation fix two path lengths below $L$
with positive sum $u$. Let $X_i$ count ordered pairs of actual walks
from vertex $i$ of these lengths ending together, with distinct
last edges when both are nonempty. These are the diagrams left
after deleting a maximal common terminal segment. Such a
reduced pair contains a cycle, since in a tree both walks
would follow the same simple path. Its only possible leaf is
the initial vertex. Hence $u>g_0$. If $u\le J$ the rooted bound
just proved gives $X_i=O(1)$ and $q^{-u/2}X_i$ is power-small.

For $J<u\le 2L$ the sixth moment
uses at most $12L<20J$ edges. A union of rank $r$ has at most
$\min(6,r)u$ edges since every member adding an edge raises rank.
The diagram count gives
\[
 \sum_i X_i^6\le n^{1+o(1)}(1+q^u/n)^6,\qquad
 q^{-u/2}X_i\le n^{1/6+o(1)}(q^{-J/2}+q^L/n).
\]
The last bound is power-small. Summing over the $O(L^2)$
length pairs preserves a power saving. To sum common continuations,
start a
nonbacktracking walk at the meeting vertex and stop at its first
unresolved departure. A prescribed $j$-step actual continuation
followed by a given unresolved departure has probability
$d^{-1}q^{-j}$. This dominates $h^{2j}/d$, so summing such
continuations costs at most $d$, even when restrictions from the
two prefixes are discarded. Identical walks cost at most $d$ by
the same argument. The uniform contribution to the squared sum
is at most $\ell U_\ell(h)^2=o(1)$. This proves the remaining
part of \eqref{e:pathrows} and the row bound in \eqref{rowp}.

\paragraph{Columns and truncation.}
The coefficient estimate in \ot{Lemma 4.4} has an absolute
constant. Indeed for any complex unit vector on $\one^\perp$,
the numerical value of $I-w A_e+w^2(qI-\D)$ is a real-coefficient
polynomial $1-xw+yw^2$ with $y\le q$, positive at both $\pm h$.
A nonreal root has modulus at least $1/\sqrt q$. A real root
inside $(-h,h)$ would require two roots on the same side of zero
there, counting multiplicity, contradicting their product
$1/y\ge 1/q$. On $|w|=hj/(j+1)$ for $j\ge1$, factorization
thus gives modulus at least $(j+1)^{-2}$. This lower bounds the
least singular value of the pencil. Cauchy's coefficient formula
applied to its inverse times $1-w^2$ gives
$\|(h^jN_j)|_{\one^\perp}\|_{\op}\le C(1+j)^2$.
Summing gives the column bound at order two using
$\|\Xi\|^2\le d$. Short paths below
$g_0/3$ are unique and their global column cube sum is at most
$1+\sum_{j\ge1}dq^{j-1-3j/2}=O(1)$. Longer paths have power-small
supremum by multiplicity. Their absolute squared column sum over
vertices is $O((1+L)^2)$ by Cauchy--Schwarz over lengths,
bounded multiplicity at each length and $dq^{j-1}q^{-j}=d/q$
for the weighted count at length $j$. The uniform corrections
have cube sum bounded by
$n^{1+o(1)}(q^{L/2}/\ell)^3=o(1)$. This gives the entry bound,
\eqref{colp} and the stub version by multiplicity and centering.

For the formal tail of \ot{(4.7)} evaluate nonnegative
majorants at $w=h q^{1/2-\varepsilon_{\rm tail}}
\le 2^{-\varepsilon_{\rm tail}}$, with $\varepsilon_{\rm tail}>0$
fixed and small. The uniform correction is at most
$n^{o(1)}q^{(1-\varepsilon_{\rm tail})L}/\ell=o(1)$.
Short-path uniqueness and bounded multiplicity for lengths
at least $g_0/3$ bound every outer majorant by $1+o(1)$.
The two-by-two middle deviation has a majorant with diagonal
$o(1)$ and off-diagonal at most $1+o(1)$, since
$B^{-1}=I-\one\one^\top/\ell$. Thus the maximum row sum
of the product with the majorant for $H_0$ is at most
$2^{-\varepsilon_{\rm tail}}(1+o(1))<1$. The geometric series
is uniformly bounded. Returning to $h$ on degrees at least $L$
gains $q^{-(1/2-\varepsilon_{\rm tail})L}$. Choose
$\varepsilon_{\rm tail}(2/3-.43a)<.005a$. The tail is bounded by
$n^{.30a}/\sqrt{\ell_0}$. For a valid pair all nonconstant
diagonal and cross terms are power-small by
$q^{-g_0/2}=n^{-.001a+o(1)}$. Any fixed number of derivatives
only costs fixed powers of $L$ and $h^{-1}$.
\end{proof}

\section{Local energy and traces}\label{traces}

Write $\Gamma=\Xi^\top W\Xi$, $Q=\Xi^\top W^2\Xi$,
$T=\Tr Q$, $L_1=\Tr\Gamma-(\ell-1)$ and
$L_0=\Tr W-(n-1)$. Let $v_*=.125a$ and $c=.03a$.
The following are the common hypotheses on a current state
from \ot{(4.9)}. We require
positive precision at every tracked point and the inequalities
\[
 |L_1|\le n^{.09a}/\alpha_*,\qquad
 |L_0|\le n^{.12a}/\alpha_*^2,\qquad
 \max_{i,j}|E_{ij}|\le n^{.37a}/\sqrt{\ell_0}.
\]
We first derive the local energy bounds from these assumptions.
The rest of the argument shows that the discounted choice
maintains the assumptions, starting at the empty pairing.
\begin{lemma}[Local energy]\label{local}
Put $B_h^+=\D+h^{-2}\alpha I$ and
$S_h=(B_h^+)^{1/2}W(B_h^+)^{1/2}$. At an early or cleanup state with $\ell\ge\ell_0$ satisfying
the bounds of Lemma~\ref{paths} and the preceding assumptions,
$\|S_h\|\le n^{v_*}/\alpha$. For an output vector $f$ and,
in the second formula, at each primary point, one has
\begin{align}
 f^\top W B_h^+ W f&\le(1+h^{-2})\|f\|^2+n^{-\delta},
                  \label{energy}\\
 \frac{\Tr\Gamma^2+h^{-2}\alpha T}{\ell}
       &=1+h^{-2}+O(n^{-\delta})                  \label{average}
\end{align}
for some absolute $\delta>0$. Output vectors here are already
projected onto $\one^\perp$.
In addition,
\begin{align*}
 \Tr\Gamma^4+\alpha^2\Tr Q^2
 &\le n^{o(1)}(n^{2c}\ell/\alpha^2+n^{4v_*}/\alpha^4),\\
 \Tr\Gamma^3+\alpha\Tr(\Gamma Q)
 &\le n^{o(1)}(n^c\ell/\alpha+n^{3v_*}/\alpha^3),
 &\|Q\|&\le n^{2v_*+o(1)}/\alpha^3 .
\end{align*}
\end{lemma}
\begin{proof}
The closest parameter requires special care. We first bound a
positive trace difference there, then use a shorter difference
to estimate individual entries. Finally a positive compression
gives the higher moments.
We give the uniformity details for the divided differences in
\ot{Lemma 4.5}. In the variable $t=\sqrt q\,h$ use
\[
 \widetilde M=M/\sqrt q=(t+t^{-1})I-\sigma A_e/\sqrt q-t\D/q,
 \quad \widetilde B=-\partial_t\widetilde M=\D/q+t^{-2}\alpha I,
 \quad \widetilde m=\sqrt q\,m_h=\frac{t}{1-t^2/q}.
\]
Here $\|\D/q\|\le3/2$, $1/2\le t<1$ eventually, and
$\widetilde m$ and its reciprocal have bounded derivatives of
every fixed order. The precise relation is
$\widetilde B^{1/2}\widetilde M^{-1}\widetilde B^{1/2}
=\widetilde m S_h/q$. Away from the closest group, integration
of the derivative from the closest primary bounds the norm of
this normalized operator by $O(1/\alpha)$.

Indeed the scalar increment from $t_*$ is
$(t_*-t)(1/(tt_*)-1)$, which is at least a constant
times $(t_*-t)t^{-2}(1-t^2)$ in this range, and
$t_*-t\gtrsim\alpha$ outside the closest group.
Here and below $\gtrsim$ and $\lesssim$ denote inequalities up to
a fixed positive constant.

At the closest point freeze $\widetilde B$ and put $X=\widetilde B^{-1/2}\widetilde M
\widetilde B^{-1/2}$ and $S_X=X^{-1}$. In normalized coordinates
the pencil at $t_*-x$ is $X+xI+\gamma(x)\widetilde B^{-1}$,
where $\gamma(x)=x^2/(t_*^2(t_*-x))$. Thus $\gamma'(x)=O(x)$ and all higher fixed
derivatives are bounded. Write $\Delta_t=n^{-c+o(1)}\alpha_*$
for the equal step in $t$ and $k=\lceil10/c\rceil$. With $\widetilde B$ frozen at $t_*$, the trace of
$(X+xI+\gamma(x)\widetilde B^{-1})^{-1}$ at a node $x=j\Delta_t$,
$0\le j\le k$, equals
\[
 \widetilde m(t_*-x)
  \big[(\ell-1)/q+t_*^{-2}\alpha_*(n-1)\big]
       +O(n^{.12a+o(1)}/\alpha_*).
\]
Consequently the sum of the nodal traces with weights
$(-1)^j\binom{k}{j}$ is
$O_k(n^{.12a+o(1)}/\alpha_*+n\Delta_t^k)$.
This follows by expanding the frozen trace into the two trace
errors and applying the $k$th difference to the smooth main term.
For clarity, in the comparison with the linear pencil the
nonnegative expression in \ot{(4.13)} is
\[
 \mathcal B=\sum_{\lambda\in\operatorname{spec} S_X}
            \lambda\prod_{j=1}^k\frac{j\Delta_t\lambda}
                                      {1+j\Delta_t\lambda}.
\]
\noindent We claim that the difference between the alternating sum and $\mathcal B$
is $o(1)+o(\mathcal B)$. To show this, let
$Y(x)=X+xI+\gamma(x)\widetilde B^{-1}$, $x_j=j\Delta_t$ and
$\mathcal N_j=Y(x_j)^{-1}$. For a matrix-valued function $F_0$
we use the entrywise divided difference
\[
 F_0[x_i,\ldots,x_j]=
 \sum_{m=i}^j \frac{F_0(x_m)}
 {\prod_{i\le b'\le j,\ b'\ne m}(x_m-x_{b'})}.
\]
The product rule for divided differences
applied recursively to $Y^{-1}Y=I$ gives
\[
 Y^{-1}[x_0,\ldots,x_k]=
 \sum_{0=i_0<\cdots<i_p=k}(-1)^p\mathcal N_0
 \prod_{j=1}^p
 \big(Y[x_{i_{j-1}},\ldots,x_{i_j}]\mathcal N_{i_j}\big),
\]
where factors retain their order. Multiply the trace by
$(-1)^k k!\Delta_t^k$. Taking all spans of length one and
replacing $Y$ by $X+xI$ gives exactly $\mathcal B$ by
diagonalization. To bound the remaining terms, observe that
$\Tr W=O(n)$, $\|\widetilde M\|\le n^{o(1)}$ and
$\alpha_* I\preceq\widetilde B\preceq C I$ place the spectrum
of $S_X$ in a polynomial range,
so there are $O(\log n)$ dyadic blocks. At positive nodes the
Neumann factor for the nonlinear correction is
$O(\Delta_t/\alpha_*)=n^{-c+o(1)}$, by
$\|(X+x_jI)^{-1}\|\le x_j^{-1}$. Truncating at a sufficiently
large fixed order gives total error $o(1)$, since the other
factors in the fixed-order difference have polynomial norm.
Insert the spectral blocks of $S_X$ in all linear inverse
factors. For the largest block scale $\lambda_0$ in a product put
$s_0=\min(\lambda_0,\Delta_t^{-1})$. In the ordered
divided-difference product rule of \ot{Lemma 4.5}, a first
difference correction costs $O(\Delta_t/\alpha_*)$, and a span
$j\ge2$ replacing $j$ first differences costs
$O(\alpha_*^{-1}s_0^{1-j})$. Indeed, cyclically starting
the trace at a largest block of rank $r_0$ costs a factor $r_0$.
The zero-node inverse costs $O(\lambda_0)$ and each positive-node
inverse costs $O(s_0)$. A span $j\ge2$ omits $j-1$ of the latter
bounds and inserts a divided difference of norm $O(1/\alpha_*)$.
The comparison scale is consequently
$r_0\lambda_0(\Delta_t s_0)^k$, bounded by a
fixed multiple of its contribution to $\mathcal B$. Thus above
$n^{c/2}/\alpha_*$ every error has a power saving. Below that
threshold use absolute bounds. A span of length one, including
its next inverse and one step factor, costs $n^{-c/2+o(1)}$.
A span of length $j\ge2$ costs at most
$O_j(\Delta_t^j n^{c/2}/\alpha_*^2)\le n^{-jc/2+o(1)}$.
Hence the absolute sum in the lower range is at most
$n^{1+o(1)}(n^{c/2}/\alpha_*)n^{-kc/2}=o(1)$. This justifies the
comparison also when the step includes the factor $\sqrt q$.

\paragraph{Passing from the trace to individual entries.}
For eigenvalues above $1/\Delta_t$ the product in $\mathcal B$
is bounded below by an absolute positive constant. Returning to
$S_h$ multiplies by $q/\widetilde m=n^{o(1)}$. At the closest
point its spectral tail above $q/(\widetilde m\Delta_t)$
therefore has trace at most
$n^{.12a+o(1)}/\alpha<n^{v_*}/\alpha$. The monotone precision
comparison in \ot{Lemma 4.5} transfers this bound to the
auxiliary parameters. For the comparison, the earlier precision is larger in positive
semidefinite order, and $\widetilde B$ at an auxiliary point is
within a factor $1+O(n^{-c+o(1)})$ of its primary value.
This gives eigenvalue comparison by the variational principle.
The cutoffs so obtained are bounded by $n^{c+o(1)}/\alpha$.
For the individual diagonal bounds at a primary point, freeze
$\widetilde B$ there and use the nearby auxiliary at distance
$x=n^{-.16a+o(1)}\alpha$. In these frozen coordinates write
$X_0=\widetilde B^{-1/2}\widetilde M\widetilde B^{-1/2}$
and $\gamma_0(x)=x^2/(t^2(t-x))$. The difference quotient of
the two inverses in these coordinates is bounded above and
below by $X_0^{-2}$ times $1+O(x/\alpha+x\|X_0^{-1}\|)$
in the sense of quadratic forms. Indeed the increment lies
between $xI$ and $x(1+O(x/\alpha))I$, so invert these two
commuting comparisons and subtract. The relative error is
$n^{(.125-.16)a+o(1)}$. Undoing the conjugation, the comparator
becomes $\widetilde m^2 W\widetilde B W$.
The entry error after
division by the step is at most
$n^{.53a+o(1)}/(\alpha_*\sqrt{\ell_0})=n^{-.045a+o(1)}$.
For this calculation the difference of the two entries of
$\widetilde M^{-1}=\widetilde m(P+E)$ uses the common cap for $E$.
The nonconstant coefficients of a diagonal path entry have a
power saving even after differentiation, since any positive-length
actual return has length at least $g_0$ and the uniform corrections
are power-small. For the averaged comparison, sum the stub
entries first and apply the bound on $L_1$ before dividing
by $\ell x$. The resulting error is at most
$n^{.25a+o(1)}/(\ell_0\alpha_*^2)$.
The leading term in the
normalized variable is $\widetilde m'/\widetilde m^2=t^{-2}+q^{-1}$.
Multiplication by $q$ gives precisely $1+h^{-2}$, and all
additive errors still have a power saving. This yields
\eqref{energy} and \eqref{average}. For the averaged identity
use $\ell^{-1}\sum_x\|\xi_x\|^2=1+O(d/\ell)$.
For any auxiliary at distance $x$ below that primary use
\[
 (X_0+xI+\gamma_0(x)\widetilde B^{-1})^{-1}=
 (I+(X_0+xI)^{-1}\gamma_0(x)\widetilde B^{-1})^{-1}(X_0+xI)^{-1}.
\]
The first factor has norm at most $1+O(x/\alpha)$ and the
second shortens every vector relative to $X_0^{-1}$ by the
spectral theorem. Changing the frozen $\widetilde B$ and
$\widetilde m$ costs at most another relative $O(x/\alpha)$.
As $x/\alpha\le n^{-c+o(1)}$, this gives \eqref{energy}
at the auxiliaries as well.

For the higher moments take $Y_h=[\Xi,h^{-1}\sqrt\alpha\, I]$
with vertex coordinates on $\one^\perp$. The positive matrix
$Y_h^\top W Y_h$ has the same nonzero eigenvalues as $S_h$,
and the stub block of its square is $\Gamma^2+h^{-2}\alpha Q$.
Its trace on this block is $O(n^{o(1)}\ell)$ by \eqref{energy}.
To bound the stub traces of the third and fourth powers, multiply
this last bound by one or two powers of the cutoff, respectively.
Above the cutoff the trace of each power is bounded by the
corresponding power of the tail trace. This proves the displayed
moment bounds, since the third power contributes at least
$\Tr\Gamma^3+h^{-2}\alpha\Tr(\Gamma Q)$ and the fourth contributes
at least $\Tr\Gamma^4+h^{-4}\alpha^2\Tr Q^2$. The bound on
$\|Q\|$ follows from the square.
\end{proof}

\begin{lemma}[Trace and diagonal statistics]\label{low}
In the early phase expose an ordered pair of distinct unresolved
stubs uniformly subject to vertex distance greater than $g_0$.
Use the statistics specified in the proof, following
\ot{Sections 5.1 and 5.3}.
Assume at the current step the structural bounds, the stronger
early bounds \eqref{earlytrace}--\eqref{lowbounds} below, including
the lower bound on $T$ at primaries, and $\max |E_{ij}|\le
d_m:=n^{.33a}/\sqrt{\ell_0}$. The conditional estimates and
discounted choice propagate the bounds
\begin{align}
 |L_1|&\le n^{.075a}/\alpha_*,
 & |L_0|&\le n^{.105a}/\alpha_*^2,\label{earlytrace}\\
 T&\ge n^{-\theta/2}(n^{-1}+\alpha/\ell)^{-1}
                  &&\text{at primaries},\label{Tlower}\\
 T_S:=\sum_{x\in S}E_{xx}^2&\le n^\eta,
 &T_V:=\sum_{i\in \VertSet} E_{ii}^2&\le n^\eta n/\ell_0 .\label{lowbounds}
\end{align}
Here $\theta>0$ is sufficiently small, and the loss exponent $\eta>0$
can be arbitrarily small. The assertion concerns histories built by the joint
choice rule, with the displayed bounds in force up to the current step.
\end{lemma}
\begin{proof}
We first derive the conditional trace bounds and then control
the surviving diagonal increments. These calculations follow
\ot{Lemmas 5.2--5.6 and 5.8}. All estimates below keep the
coefficient of a possible multiplicative drift separate from
the additive errors.

For this proof put $D=\Gamma-\Pi_\ell$ in stub space. The path estimates,
the current diagonal cap and \eqref{energy} imply
\[
 \sum_x D_{xx}^2\le n^{\eta+o(1)},\qquad
 \max_x\sum_y D_{xy}^2\le n^{o(1)},\qquad
 \E\|D_p\|^2\le n^{\eta+o(1)}/\ell ,
\]
where a subscript $p$ means restriction to a selected ordered
pair $p=(u,v)$. On allowed pairs $\|D_p\|$ is power-small.
Write $\E_{\ne}$ for the unrestricted uniform mean over distinct
stubs. A nonnegative mean increases under validity and survival
conditioning by at most a factor $1+O((D_g+1)/\ell)$.
For a signed mean we first subtract the omitted summands.
For centered matrices $U,V$ with $U$ symmetric, direct summation
gives
\begin{align*}
 \E_{\ne}\Tr(H_0U_p)&=0,\qquad
 \E_{\ne}\Tr(BU_p)=2\Tr U/(\ell-1),\\
 \E_{\ne}\Tr(FU_pFV_p)&=
 \frac{2}{\ell(\ell-1)}
 \left(\Tr U\Tr V+\Tr(UV)-2\sum_x U_{xx}V_{xx}\right).
\end{align*}
In fact $\sum_{u\ne v}U_{uv}=-\Tr U$, and the last trace
expands as $U_{vv}V_{uu}+U_{uu}V_{vv}+U_{uv}(V_{uv}+V_{vu})$.
Here centered means that all row and column sums vanish.
\paragraph{Trace multipliers.}
Write $G_p,K_p,Q_p^{\rm tr},J_p$ for the principal
blocks on the chosen pair of $\Gamma,\Gamma^2,Q,\Gamma Q$,
respectively. The exact starting identities, from
\eqref{exposure} and $\D'=\D-\pairmat B\pairmat^\top$, are
\begin{align*}
 \Delta L_0&=-\Tr(H Q_p^{\rm tr}),\\
 \Delta L_1&=2-\Tr(B G_p)-\Tr(HK_p)+\Tr(BG_pHG_p),\\
 \Delta T&=-\Tr\big(B(I-G_pH)Q_p^{\rm tr}(I-HG_p)\big)
             -2\Tr(HJ_p)+\Tr(HQ_p^{\rm tr}HK_p).
\end{align*}
Use the exact expansion
$H=H_0-H_0D_pH_0+H_0D_pHD_pH_0$.
Since $G_p=B^{-1}+D_p$ and $H_0 B^{-1}H_0=h^2B$,
\begin{align*}
 \Delta L_1={}&2\Tr(H_0D_p)-(1+h^2)\Tr(BD_p)-\Tr(H_0K_p)\\
 &+\Tr(H_0D_pH_0K_p)+O(n^{o(1)}\|D_p\|^2).
\end{align*}
Here $(\Gamma^2)_{xx}\le n^{o(1)}$ and $Q_{xx}\le n^{o(1)}/\alpha$
by \eqref{energy}. In the single-deviation term replacing $H_0$
by $-\sigma h F$ costs $n^{o(1)}/\ell$. Applying the contractions
above, with $\Tr D=L_1$, gives the coefficient of $L_1$
before conditioning in \ot{(5.4)},
\[
       \frac{2}{\ell-1}
       \left[h^2\left(\frac{\Tr\Gamma^2}{\ell}-1\right)-1\right].
\]
Its positive part is power-small divided by $\ell$, as follows
by applying \eqref{energy} to each stub and averaging. The
remaining mean uses $\Tr(D\Gamma^2)=\Tr\Gamma^3-\Tr\Gamma^2$,
the same-index subtraction, the quadratic remainder and the
$O(D_g/\ell)$ fraction of excluded pairs. Thus the additive
error in the mean of $\Delta L_1$ is at most
\[
 n^{o(1)}\left(
 \frac{n^\eta+D_g}{\ell}+\frac{n^c}{\ell\alpha}
 +\frac{n^{3v_*}}{\ell^2\alpha^3}\right).
\]
For $\Delta L_0$ the same calculation uses
$|\Tr(DQ)|\le\Tr(\Gamma Q)+T$. The second moments of the
ideal swap terms are bounded by fixed multiples of
$\Tr\Gamma^4/\ell^2$ and $\Tr Q^2/\ell^2$, respectively, with
the $O(1/\ell)$ same-end coefficients included by
Cauchy--Schwarz. Other terms use the bound on $\E\|D_p\|^2$.
Lemma~\ref{local} therefore gives, up to factors $n^{o(1)}$,
\begin{align*}
 \E(\Delta L_1)^2+\alpha^2\E(\Delta L_0)^2
 &\lesssim \frac{n^{2c}}{\ell\alpha^2}
          +\frac{n^{4v_*}}{\ell^2\alpha^4}+\frac{n^\eta}{\ell},\\
 |\E\Delta L_0|&\lesssim
 \frac{|L_1|+n^\eta+D_g}{\ell\alpha}
 +\frac{n^c}{\ell\alpha^2}+\frac{n^{3v_*}}{\ell^2\alpha^4}.
\end{align*}
With square statistics at scales $n^{.065a}/\alpha_*$ and
$n^{.095a}/\alpha_*^2$, the normalized cumulative first and second
budgets in \ot{Lemma 5.4} have power savings. In particular,
$\ell_0\alpha_*^2=n^{1.15a+o(1)}$, the bulk mean term for $L_1$
costs $n^{-.035a+o(1)}$, and the transfer $L_1$ to $L_0$ costs
$n^{-.020a+o(1)}$. The initial $L_1=1-d$ is negligible. For clarity, a square statistic at scale $b_0$
is $1+(X/b_0)^2$. If $\E\Delta X=a_0X+r_0$, its expected
multiplier is at most
$1+2(a_0)_++|r_0|/b_0+\E(\Delta X)^2/b_0^2$ by
$2|X/b_0|\le1+(X/b_0)^2$.

\paragraph{A lower bound on the trace of $Q$.}
For $T$ replace $G_p,H$ by $B^{-1},H_0$ in the first and last
terms of its update. The error on valid pairs is at most a
power-small multiple of $\Tr Q_p^{\rm tr}$, since $K_p$ has
norm $n^{o(1)}$. The same two contractions, using
$\Tr(\Gamma^2 Q)\le\|\Gamma\|^2T$, give the preceding coefficient
of $L_1$ as the leading relative drift of $T$. The cross and
exclusion errors in these two terms are bounded by
$n^{o(1)}(1+D_g+\|\Gamma\|^2)/\ell^2$ in relative units.
By \eqref{average} the resulting lower bound is
$-n^{o(1)}\alpha T/\ell^2-n^{-\delta}/\ell$ for some $\delta>0$.
It remains to bound the term involving $J_p$. Use
$\|\Gamma\|\le n^{v_*}/\alpha$, $\|Q\|$ from Lemma~\ref{local}
and the omitted partner count. More explicitly, measure the
relative errors from $J_p$ in units of $1/\ell$. Exclusions and
the change of swap coefficients contribute at most
$n^{o(1)}(D_g+1)n^{v_*}/(\alpha^{3/2}\sqrt{\ell T})$.
The single-deviation contraction and the remainder with at least
two deviations contribute, respectively, at most
\[
 n^{o(1)}\frac{|L_1|\|\Gamma\|+\|\Gamma\|^2+\|\Gamma\|}{\ell},
 \qquad \frac{n^{\eta+v_*+o(1)}}{\alpha^2T}.
\]
Indeed $|(\Gamma Q)_{xy}|\le n^{o(1)}\sqrt{(Q^2)_{yy}}$
and $\sum_y\sqrt{(Q^2)_{yy}}\le\sqrt{\ell\|Q\|T}$.
The single-deviation contraction uses
$\Tr(D\Gamma Q)=\Tr(\Gamma^2Q)-\Tr(\Gamma Q)$ and
$\sum_x|(\Gamma Q)_{xx}|\le\|\Gamma\|T$, the latter by
diagonalizing $Q$ and applying Cauchy--Schwarz to each eigenvector.
The quadratic remainder uses
$\max_{x,y}|(\Gamma Q)_{xy}|\le n^{v_*+o(1)}/\alpha^2$.
Each displayed error is power-small by \eqref{earlytrace}--\eqref{Tlower}
for small enough $\theta,\eta$.
For second moments, $\|\Gamma Q\|_F^2\le\|\Gamma\|^2\|Q\|T$
handles off-diagonal terms. The identity $H=H_0-H_0D_pH$
gives $|H_{uu}|\le C(\ell^{-1}+|D_{vv}|+|D_{uv}|)$.
For fixed $u$ the mean of its square over valid partners is at most
$n^{\eta+o(1)}/\ell$. Since
$\sum_x(\Gamma Q)_{xx}^2\le n^{o(1)}\Tr Q^2$ and the two
outer terms are bounded by $n^{o(1)}\Tr Q_p^{\rm tr}$,
we obtain \ot{(5.10)} in the form
\[
 \E(\Delta T)^2\le n^{o(1)}T\left(
 \frac1{\alpha\ell}+\frac{n^{4v_*}}{\alpha^5\ell^2}
 +\frac{n^{2v_*+\eta}}{\alpha^3\ell^2}\right).
\]
After division by $T^2$, the sum includes
$n^{4v_*+\theta+o(1)}
((n\alpha_*^5\ell_0)^{-1}+(\alpha_*^4\ell_0^2)^{-1})=o(1)$
by a power. The maximum step is at most
$n^{v_*+o(1)}/\alpha^2$, a power-small fraction of $T$ by
\eqref{Tlower}. Use $(1+y)^{-1}\le1-y+2y^2$ for $|y|\le1/2$.
Consequently
\[
 \E(1/T')\le(1+u_\ell^{\rm inv})/T+n^{o(1)}\alpha/\ell^2,\qquad
                  \sum u_\ell^{\rm inv}=o(1).
\]
For $b_\ell^{\rm inv}=n^{-1}+\alpha/\ell$ use $1+n^{-\theta/4}/(Tb_\ell^{\rm inv})$.
The additive contribution sums to at most
$n^{-\theta/4+o(1)}\sum\ell^{-1}=o(1)$, giving \eqref{Tlower}.

\paragraph{Diagonal squares.}
Let $\eta_0$ be a preliminary loss smaller than $\eta$.
For each entry the absolute value of the signed mean of
$\Delta E_{ij}$ conditional on survival is at most
\begin{equation}\label{mu}
 \mu_\ell=n^{o(1)}\left[
 \frac{n^{v_*}/\alpha_*+n^{\eta_0}q^{L/2}+D_g}{\ell^2}
 +\frac{n^{\eta_0}}{\ell^{3/2}}+\frac{d_m^2}{\ell}\right].
\end{equation}
Here are details giving \ot{(5.11)} directly. Write
$w_i(x)=f_i^\top W\xi_x$. Both $w_i$ and $p_i$ are centered
rows with squared sums at most $n^{o(1)}$ by \eqref{energy}
and \eqref{e:pathrows}. On the old axes the increment is
\[
 -f_i^\top W\pairmat H\pairmat^\top W f_j+
 [f_i^\top P\pairmat H_P\pairmat^\top P f_j]_{<L},
\]
where brackets keep the indicated degrees in the formal series.
This follows from \eqref{exposure}, since the coefficients
below $L$ agree for $W$ and $P$. Expand the middle inverse in
both terms through one deviation as above. For $P$ the deviation
is $\pairmat^\top P\pairmat-B^{-1}$. In terms involving only
$H_0$ the unrestricted mean vanishes, coefficientwise for $P$,
by centering and the first contraction identity.
To impose survival
and validity one subtracts pairs touching at most two fixed labels
and pairs in the forbidden graph. For the latter, the matrix of
forbidden pairs has norm at most $D_g$ by the maximum row and
column sums. For the former, summing the unrestricted centered
row over the other endpoint leaves only the omitted coordinates.
Thus bounded row norms up to $n^{o(1)}$ give a correction
$O(n^{o(1)}(D_g+1)/\ell^2)$ as in \ot{Lemma 5.6}.
For the single-deviation term, a non-swap correction to $H_0$
costs $O(1/\ell)$ times the mean absolute product of two outer
entries, hence $n^{o(1)}/\ell^2$. With two pure swaps, the
numerator for the same outer endpoint $u$ includes
\[
 \sum_{u\ne v} w_i(u)w_j(u) D_{vv}
 =L_1\sum_u w_i(u)w_j(u)-\sum_u w_i(u)w_j(u)D_{uu}.
\]
For opposite outer endpoints use the bilinear contraction
with $D$, of norm at most $\|\Gamma\|+1$, minus its diagonal.
Deleting at most two stub labels changes the diagonal trace
by $O(n^{o(1)})$ and restricts the two rows in these contractions.
Removing forbidden pairs costs at most $n^{o(1)}D_g$ in
the numerator by the same degree estimate. For $P$ one may
bound absolute coefficients directly with $\sum_x\mathcal J_x$
or the maximum row sum of the symmetric matrix
$(\mathcal C_{xy})$. Both cost at most $n^{o(1)}q^{L/2}$.
This proves the first summand of \eqref{mu}, since
$|L_1|+\|\Gamma\|\le 2n^{v_*}/\alpha_*$.

For the quadratic remainder, set
$r=(w_i(u),w_i(v))^\top$. By the swap in $H_0$,
\[
 \|D_pH_0r\|^2\le C\left(
 |w_i(u)|^2(\ell^{-2}+D_{vv}^2+D_{uv}^2)
 +|w_i(v)|^2(\ell^{-2}+D_{uu}^2+D_{uv}^2)\right).
\]
At fixed $u$, the sum over $v$ of the first parenthesis
multiplying $|w_i(u)|^2$ is bounded by
$n^{o(1)}+\ell O(d_m^2)$ from \eqref{e:returns},
the entry cap and the squared row bound for $D$.
Average and use Cauchy--Schwarz on the two sides of the
bounded middle matrix $H$. This costs at most
$n^{o(1)}(\ell^{-2}+d_m^2/\ell)$. For the truncated term
the same bound follows with coefficientwise majorants.
Indeed the absolute series for $H_P$ is bounded on allowed pairs
by the geometric estimate of Lemma~\ref{paths}.

A surviving stub changes by $(\xi_u+\xi_v)/(\ell-2)$.
For either selected axis the new error against a fixed old
output has mean absolute value at most $n^{o(1)}/\sqrt\ell$.
The old error has this bound by its row sum of squares, and
in each update one outer row is bounded pointwise while the
other has this first-moment bound by Cauchy--Schwarz.
This applies to the truncated term by \eqref{e:pathrows}.
Changing both axes at once costs $O(n^{o(1)}/\ell^2)$.
This proves \eqref{mu} including recentering.

For the diagonal variance we give a direct version of
\ot{(5.14)--(5.15)}. In the preceding update, terms with distinct
outer endpoints have second moment at most $n^{o(1)}/\ell^2$
by the two squared row bounds, also for the truncated term.
Recentring satisfies the same estimate by its pointwise bound.
For equal outer endpoints use $H=H_0-H_0D_pH$ and
$\|H\|\le Ch$ to get
\[
 |H_{uu}|\le C/\ell+
 Ch^2\big(\mathcal J_v+|E_{vv}|+|D_{uv}|\big).
\]
For $H_P$ the absolute series satisfies
\begin{equation}\label{e:Habs}
 |(H_P)_{uu}|_{\rm abs}\le C/\ell+Ch^2(\mathcal J_v+\mathcal C_{uv}),
\end{equation}
where the absolute series means the sum of absolute coefficients
weighted by the corresponding powers of $h$. Apart from
$Ch^2|E_{vv}|$, the squared sums over valid $v$ at fixed $u$
are at most $n^{o(1)}$. After multiplying by a squared outer
entry these terms have second moment at most $n^{o(1)}/\ell^2$
per output. The exceptional term, summed in second moment
over surviving diagonal labels from a set $X=\VertSet$ or $S$,
is at most
\[
 \frac{C h^4 T_S}{\ell^2}
 \sum_{u\in S}\sum_{i\in X}|w_i(u)|^4.
\]
For each $u$ the inner sum is $O(d)$ for stubs and $O(1)$ for
vertices, by \eqref{colp} and $dn d_m^4=o(1)$. Thus for stubs
the coefficient of $T_S$ is $O(dh^4)/\ell=o(1)/\ell$,
including the constant from splitting the finitely many terms.
Deletion removes $(2-o(1))T_S/\ell$ in expectation. The
first-order cost $2\mu_\ell\sqrt{\ell T_S}$ can be absorbed
by part of this deletion plus $O(\ell^2\mu_\ell^2)$ by Young's
inequality. Consequently the additive drift is at most
$n^{o(1)}(\ell^2\mu_\ell^2+n^{\eta_0}/\ell+d_m^4)$.
Its sum is at most $n^{2\eta_0+o(1)}$ by \eqref{radii},
\eqref{alpha} and $dn d_m^4=o(1)$. Normalize and extract with
two successively larger small powers. For the vertex diagonal
the copy variance is at most
$n^{o(1)}(T_S/\ell+nd_m^2/\ell^2)$ and the other variance at most
$n^{1+o(1)}(n^{\eta_0}/\ell^2+d_m^4/\ell)$.
For the first-order bound apply Cauchy--Schwarz in the vertex index and use
$\sqrt{\ell_0}\sum\mu_\ell\le n^{\eta_0+o(1)}$.
More explicitly, normalize the stub sum by $n^{\eta/8}$,
taking $2\eta_0<\eta/8$. This gives $T_S\le n^{\eta/4}$ after
extraction. Normalize the vertex sum by $n^{\eta/2}n/\ell_0$.
After division by this scale its cumulative variance bound is
$o(1)$ by the improved stub bound. The sum of the normalized linear
terms in the multiplier is at most
$O(n^{-\eta/4}\sqrt{\ell_0}\sum_\ell\mu_\ell)$ by
$2x\le1+x^2$ for $x\ge0$. Both costs are $o(1)$ for small enough
$\eta_0$. This gives \eqref{lowbounds}. At the empty pairing $W=P=I$ on $\one^\perp$, since
$A_e=0$ there and $\D=dI$ there. Thus both diagonal sums start
at zero, and $T=d(n-1)$.
\end{proof}

\section{Closing the initial pairing}\label{close}

We now supply the missing entry bound for Lemma~\ref{low}.
The moment order must compensate for the number of labels and
the accumulated discount. It is essential that the coefficient
in front of $1/\ell$ below can be fixed before choosing this order.

\begin{lemma}[High moments]\label{moment}
Assume the current hypotheses of Lemma~\ref{low}. Fix a sufficiently
large even integer $p$. Let $B_e=n^{.31a}/\sqrt{\ell_0}$, $z_{ij}=E_{ij}/B_e$,
and for $X,Y\in\{\VertSet,S\}$ define
\[
 \Phi_{XY}=\E_{i\in X,j\in Y}|z_{ij}|^p,\qquad
 \Psi_X=\E_{i\in X}|z_{ii}|^p,\qquad
 Z=1+\sum_{X,Y}\Phi_{XY}+\sum_X\Psi_X .
\]
Label averages are uniform with independent indices in $\Phi_{XY}$.

For a suitable choice of the losses in Lemma~\ref{low},
\[
 \E Z'\le(1+20/\ell+u_\ell^{\rm err})Z,\qquad
 u_\ell^{\rm err}\ge0,\qquad
 \sum_{\ell\ge\ell_1}u_\ell^{\rm err}=o(1).
\]
\end{lemma}
\begin{proof}
We use the signed mean for the first power of the increment.
The intermediate powers have a saving by interpolation. At the
highest power the saving comes instead from $h\le1/\sqrt q$.

Every row second average of $z$, and both diagonal second averages,
are at most $n^{-\beta}$, say $\beta=.2a$. For averaging over
stubs use \eqref{energy} and \eqref{rowp}, for vertices use
$\|Wf\|^2\le n^{o(1)}/\alpha$ and the coefficient operator bound,
and for diagonals use \eqref{lowbounds}. The respective bounds
are $n^{-.62a+o(1)}$, $n^{-.97a+o(1)}$ and $n^{\eta-.62a+o(1)}$.
For example, the second is $n^{o(1)}/(n\alpha_* B_e^2)$. For the interpolation step apply
H\"older to the second and $p$th powers with weights
$(p-k)/(p-2)$ and $(k-2)/(p-2)$. Since $(k-2)/(p-2)\le k/p$, for
$2\le k<p$ any such average obeys
\begin{equation}\label{int}
   \E|z|^k\le n^{-\delta_p}(1+\E|z|^p)^{k/p},
       \qquad \delta_p=\beta/(2(p-2)).
\end{equation}
For the decomposition on survival, set
$H_P=(H_0^{-1}+\pairmat^\top P\pairmat-B^{-1})^{-1}$
and $T_P=I-P\pairmat H_P\pairmat^\top$. On old vectors the
increment of the error is
\[
 T_P(E-E\pairmat H\pairmat^\top E)T_P^\top-E
    -[P\pairmat H_P\pairmat^\top P]_{\ge L}.
\]
Here the bracket subtracts the polynomial of degrees below $L$
from the indicated function of $h$. This identity follows by
subtracting the two updates in \eqref{exposure} and truncating the
second as in \ot{Lemma 5.10}. A surviving stub $x$ also changes
its vector to $\xi_x+(\xi_u+\xi_v)/(\ell-2)$. After dividing by
$B_e$, write the increment as a sum of the linear part from
$T_P E T_P^\top-E$ and a remainder $\mathcal R_{ij}$.
If $s_1,s_2$ are endpoints in $\{u,v\}$ and $\bar s_k$
is the endpoint opposite $s_k$ for $k=1,2$, the leading linear terms, up to signs
and transposition, are
\begin{equation}\label{lin}
 h p_i(s_1)z_{\bar s_1 j},\qquad
 h^2 p_i(s_1)p_j(s_2)z_{\bar s_1\bar s_2}.
\end{equation}
Indeed the linear update applies $T_P$ and its
transpose to $E$ and subtracts $E$. Using the pure swap gives \eqref{lin}.
Remaining coefficients have a power saving. For a one-axis
term in which the outer and input stub indices coincide, and for a two-axis input
$z_{s_1s_1}$ retaining $p_i(s_1)$, a factor $(H_P)_{s_1s_1}$
is present. The estimate of \ot{(5.21)} reads
\begin{equation}\label{Hss}
 \E_{\bar s_1}|(H_P)_{s_1s_1}|^k\mathbf{1}_{\rm valid}
      \le n^{\eta_0+o(1)-c_0(k-2)}/\ell,\qquad 2\le k\le p .
\end{equation}
Here the expectation is uniform in the other endpoint and
the indicator restricts to valid pairs. This follows by squaring
\eqref{e:Habs}, averaging using \eqref{e:pathrows} and
\eqref{e:returns}, then bounding the remaining $k-2$ factors
by $n^{-c_0}$, for example with $c_0=.0005a$.
We use $\eta$ for
the diagonal sums and $\eta_0$ for the structural return bounds.
First take $\eta$ smaller than the trace and localization margins,
then take $\eta_0<\min\{\eta/10,\delta_p/2,c_0(p-2)/2\}$,
decreasing it further if needed in Lemma~\ref{low}.
\paragraph{Remainder in the entry update.}
We next verify the residual estimate of \ot{(5.18)} in the form
\[
 \|\mathcal R_{ij}\|_\infty=o(1),\qquad
 \E|\mathcal R_{ij}|^2\le
 \frac{n^{o(1)}}{B_e^2}
 \left(\frac{n^{\eta_0}}{\ell^2}+\frac{d_m^4}{\ell}\right).
\]
For the nonlinear term, put
$b_i(u)=f_i^\top T_P E\xi_u$. Then
\[
 |b_i(u)-E_{iu}|\le C d_m(\mathcal A_{iu}+\mathcal A_{iv}),
\]
and likewise at $v$. Thus the entries of the unscaled nonlinear
term are $O(d_m^2)$. In its products $b_i(u)H_{uv}b_j(v)$
or $b_i(u)H_{uu}b_j(u)$, replacing either $b$ by its difference
from the corresponding $E$ costs $n^{o(1)}d_m^4/\ell$ in
second moment by \eqref{e:pathrows}. The distinct-end product
$E_{iu}H_{uv}E_{jv}$ costs $n^{o(1)}/\ell^2$ by the squared
rows. For $E_{iu}H_{uu}E_{ju}$ use the bound for $H_{uu}$
in the proof of Lemma~\ref{low}. Its conditional square at
fixed $u$ is bounded by $n^{o(1)}/\ell+O(d_m^2)$. Averaging
$|E_{iu}E_{ju}|^2$ in $u$ costs at most $n^{o(1)}d_m^2/\ell$.
The formal tail has second moment at most $n^{o(1)}/\ell^2$
by the same distinct-end argument and \eqref{e:Habs} for equal
endpoints, using absolute series before dropping the degree
restriction. On all old axes the updated error is $O(d_m)$
by the displayed difference identity and Lemma~\ref{paths},
so recentering costs $O(d_m/\ell)$ pointwise. In total the
supremum after scaling is bounded by a constant times
$(d_m^2+n^{.30a}/\sqrt{\ell_0}+d_m/\ell)/B_e=o(1)$.
The second-moment bounds and $\mu_\ell/B_e$ are summable with a
power saving. They pay for residual terms of Taylor order
at least two and for the signed first-order term, respectively,
using $|z_{ij}|^r\le1+|z_{ij}|^p$ for $0\le r\le p$.
The first-order estimate uses the mean of the entire increment.

\paragraph{Intermediate powers.}
For $2\le k<p$ split the finite linear sum at cost $C_p$.
For nonnegative estimates the uniform pair on the valid surviving
set is dominated by twice independent uniform stubs with the
validity indicator. For a one-axis term with distinct outer and
input endpoints average the outer $k$-power using
\eqref{rowp} and average the other endpoint using \eqref{int}
in the input row. This gives
$n^{-\delta_p+o(1)}(1+R_j)^{k/p}/\ell$, where
$R_j=\E_{v\in S}|z_{vj}|^p$. With coincident indices first
integrate the unused endpoint by \eqref{Hss}, then discard the
bounded outer and interpolate. Multiplication by
$|z_{ij}|^{p-k}$ and H\"older in the labels cost at most
$n^{-\delta_p+\eta_0+o(1)}Z/\ell$. This applies also to $j=i$.

For a two-axis term retain $p_i(s_1)$ and bound the other outer
by two. A diagonal input at $\bar s_1$ uses independent diagonal
interpolation, and one at $s_1$ uses \eqref{Hss} first. An
off-diagonal input uses interpolation in $\bar s_1$ conditional
on $s_1$. For the remaining average use the measure with density
$|p_i(s_1)|^k$ on $(i,j,s_1)$, with $j=i$ for diagonal outputs.
Its marginal densities on the output and on $s_1$ are at
most $n^{o(1)}/\ell$ by \eqref{rowp}, \eqref{colp} and
$|X|\ge\ell/d$. H\"older with exponents $p/(p-k),p/k$
gives the same bound. Taking $\eta_0<\delta_p/2$
makes all intermediate contributions summably small.

\paragraph{Pure powers.}
We can afford a splitting constant $C_p$ even on the main
terms. For the first term of \eqref{lin}, sum the outer over
$s_1$ first. Its $p$-sum is at most $C_p d$, also for $j=i$.
The opposite input then averages to a pair moment. For the
second term discard one outer, average the other over $i$, and
use
\[
       |X|^{-1}\sum_{i\in X}|p_i(s_1)|^p\le C_p d^2/\ell .
\]
The input averages to a pair or diagonal moment. Thus the sum of
all leading pure powers, dropping survival indicators, costs at most
\begin{equation}\label{pure}
       \frac{C_p}{\ell}(dh^p+d^2h^{2p})Z=o(1)Z/\ell .
\end{equation}
The last step uses $p>2$, $d\to\infty$ and $h\le q^{-1/2}$.
Leftover two-axis terms use the same column estimate with the
power-small coefficient. Leftover one-axis terms with coincident
indices use \eqref{Hss} at $k=p$, and the others use the row
estimate. These costs are summable with a power saving.
We bound the coefficient in \eqref{pure} by one eventually,
without summing its little-oh term as if it were a power saving.

Dropping dead labels only decreases unnormalized sums. The
denominator change costs at most $(\ell/(\ell-2))^2\le
1+10/\ell$ for large $\ell$. Since
$(1+10/\ell)(1+1/\ell)\le 1+20/\ell$, the coefficient $20$ works independently of $p$.
\end{proof}

\paragraph{Induction.}
Choose $p$ even with $25/p<.02a$. Since $\sum_{\ell=\ell_1}^{dn}\ell^{-1}\le(1+o(1))\log n$,
the inverse discount is at most $n^{20+o(1)}$.
Extraction over at most $(n+dn)^2$ ordered label pairs gives
$\max|E_{ij}|\le B_e n^{(22+o(1))/p}<d_m$, with $B_e$
as in Lemma~\ref{moment}. All initial bounds were checked in Lemma~\ref{low}.
The structural statistics, Lemma~\ref{low} and Lemma~\ref{moment}
are used in one minimizing choice. The current caps first give
positive precision for every allowed candidate, then the
discounted sum gives the next caps. This closes the induction
through $\ell_1$. The suppression in the pure powers allows the
same moment order and statistics throughout \eqref{slow}.

\section{Cleanup and the reference on the separated set}

\begin{proposition}\label{cleanup}
At $\ell_1$ assume the conclusions of the initial pairing.
A deterministic choice of the next $b$ pairs gives the separation
of Lemma~\ref{paths} at $\ell_0$. At every tracked parameter and
for both signs, the precisions stay positive, the common bounds
at the start of Section~\ref{traces} hold and $T_S\le n^\eta$.
At each primary the final value of $T$ satisfies
\[
             T\ge n^{-\theta}(n^{-1}+\alpha/\ell_0)^{-1}.
\]
Here $\theta,\eta$ are sufficiently small positive constants,
and the incoming bound on $T_S$ uses an exponent at most $\eta/4$.
\end{proposition}
\begin{proof}
We adapt \ot{Section 6}. The first stub $u$ is prescribed,
taking the initially bad stubs first in a fixed order and then
the first surviving stub in a fixed order. The partner $v$ is
uniform among the other surviving initially clean stubs.
The key point is that the prescribed stubs are all different.
This lets us sum estimates involving $u$ along a chosen prefix,
even though only $v$ is averaged at a step.

\paragraph{Choice of statistics.}
Give initially clean stubs, initially bad stubs and vertices
levels $0,1,2$, respectively. For an entry $E_{ij}$ let $k$ be
the sum of its two levels. Put
\[
 B_{\rm c}=n^{.35a}/\sqrt{\ell_0},\qquad
 B_k=B_{\rm c}n^{4k\rho},\qquad B_{\rm up}=2B_4,\qquad
 f_b=b/\ell_0 ,
\]
where $0<\rho<.00001a$. We maintain $|E_{ij}|\le2B_k$,
so $B_{\rm up}\le n^{.37a}/\sqrt{\ell_0}$ eventually.
Use the structural statistics of Lemma~\ref{paths}, together
with the following statistics for each sign.
\begin{itemize}
\item Track $1+L_1^2/S_{\rm tr,1}^2$, $1+L_0^2/S_{\rm tr,0}^2$ and
$1+T_S/n^{\eta/2}$ at all points, where
$S_{\rm tr,1}=n^{.085a}/\alpha_*$ and $S_{\rm tr,0}=n^{.115a}/\alpha_*^2$.
At primaries also track $1+(T-T_{\rm in})^2/S_T^2$,
where $T_{\rm in}$ is the value at $\ell_1$ and
$S_T=n^{-\theta}\ell_0/\alpha$.
\item For each surviving entry use both statistics
\[
  1+\left(\frac{(\pm E_{ij}/B_k-c_{ij})_+}{n^{-\zeta_{\rm cl}}}\right)^p .
\]
Start $c_{ij}$ at one. Increase it by $n^{-2\rho}$ on a
\emph{special} surviving step, meaning that before the step
one of the selected vertices lies within distance $\lceil\rho R\rceil$
of one of the two output vertices. Other surviving steps are
called ordinary. The statistics vanish on death. We choose
$\zeta_{\rm cl}>0$ small and then the even integer $p$ large.
\end{itemize}
The scalar statistics have individual weight one. For the entry
statistics use the reciprocal of the initial family size.
We show that the inverse discounts remain bounded and that
special steps increase each comparator by $o(1)$ in total.
These facts give the conclusion by extraction, as detailed below.

\paragraph{Uniform estimates on a prefix.}
In this proof write $X\lesssim_* Y$ for $X\le n^{o(1)}Y$,
uniformly on the prefixes in question. When an upper bound is displayed
after its left side has been described in words, the same
convention allows a factor $n^{o(1)}$. Put $Q_{\rm path}=q^{L/2}$.
The useful comparisons are
\begin{align*}
 f_b Q_{\rm path}&=n^{-.02a+o(1)},&
 f_b n^{v_*}/\alpha_*&=n^{-.18a+o(1)},&
 \ell_0/(n\alpha_*)&=n^{-.35a+o(1)},\\
 b^{3/2}/\ell_0&=n^{-1/6+.3675a+o(1)},&
 f_b/B_{\rm c}&=n^{-.08a+o(1)},&
 \sqrt{\ell_0}B_{\rm c}&=n^{.35a}.
\end{align*}
Throughout, $\ell=\ell_0+O(b)$. The partner set omits $O(b)$
stubs. This also holds after conditioning on ordinary survival
of a fixed entry whenever that event is possible, since two
balls of radius $\lceil\rho R\rceil$ contain at most
$O(d^2 q^{\lceil\rho R\rceil})=n^{\rho+o(1)}$ stubs.

Write $\varepsilon_i(x)=E_{ix}$ and $w_i(x)=p_i(x)+\varepsilon_i(x)$ for a label
$i$ and stub $x$. Use the abbreviations
$A_i(x)=\mathcal A_{ix}$, $\jmath_x=\mathcal J_x$ and
$\chi_{uv}=\mathcal C_{uv}$ for the majorants of
Lemma~\ref{paths} evaluated at $h$. Thus $\jmath_x$ counts only positive-length returns
apart from uniform corrections. For $\chi_{uv}$ include the
length-zero walk if the vertices coincide. These corrections are
$\lesssim_* Q_{\rm path}/\ell_0$, including the $O(1/\ell)$
constant terms. Set $\mathfrak a_i(x)=A_i(x)+|\varepsilon_i(x)|$.

The rows $\mathfrak a_i(\cdot)$ and $\chi_{u\cdot}$, the stub columns
$\mathfrak a_{\cdot}(x)$ and the vector $(\jmath_x)_{x\in S}$ have Euclidean
norm $\lesssim_*1$. For the error rows use \eqref{energy}
for $W$ and the path bounds for $P$. The stub majorants can
be taken symmetric, so the matrix $(\mathfrak a_x(v)^2)_{x,v\in S}$
has operator norm $\lesssim_*1$ by its row and column sums.
Also $\sum_v\chi_{uv}+\sum_v\jmath_v\lesssim_* Q_{\rm path}$.
For the prescribed endpoints $u_t$ of any chosen prefix we have,
while a fixed label $i$ is alive,
\begin{equation}\label{prefix-clean}
  \sum_t \mathfrak a_{i,t}(u_t)^2+\sum_t(\jmath_{u_t}^t)^2\lesssim_*1 .
\end{equation}
Here an extra index $t$ indicates evaluation before step $t$.
Indeed, all earlier actual paths persist in the graph at the
end of the prefix. At each length $j<L$ there are $O(dq^j)$
paths from a given vertex, with bounded multiplicity for given
endpoints. Weighting their squares by $h^{2j}\le q^{-j}$,
counting at most $d$ stubs per vertex and using Cauchy--Schwarz
over lengths proves the first path bound. The return-square
bound of Lemma~\ref{paths} applies to all vertices of this
terminal graph. The uniform corrections cost
$\lesssim_* Q_{\rm path}^2/\ell_0=o(1)$ in squared sum over
all initial stubs, and $bB_{\rm up}^2=o(1)$ covers the errors.
This proof also bounds the squared sum over $t$ of the actual
part of $\chi^t_{u_t v}$ for each fixed initial stub $v$,
even if $v$ later dies. These are the prefix estimates of
\ot{Lemma 6.2} with the degree factors retained.

\paragraph{Persistence of the traces.}
We give the details of the fixed-endpoint calculation in
\ot{Lemma 6.3}. For the chosen pair $p=(u,v)$ let $G_p$ again be its principal
block of $\Gamma$. In the trace identities in the proof of
Lemma~\ref{low} split the terms involving $H$ using
\[
  \|H+\sigma hF\|\lesssim_*
  \jmath_u+\jmath_v+\chi_{uv}+B_{\rm up}+\ell^{-1}.
\]
This follows from \eqref{exposure}, whose inverse exists
for all candidates by the current bounds. The same bounds
give positivity after each candidate exposure. For $L_1$,
$2-\Tr(BG_p)+\Tr(BG_pHG_p)$ is bounded by the displayed
right hand side as well, by evaluation at $B=G_p=I$,
$H=-\sigma hF$ and expansion of the difference.

Lemma~\ref{local} gives the following bounds on the three
matrices contracted against the ideal swap. Each bound allows
a factor $n^{o(1)}$.
\[
\begin{array}{c|cc}
 \text{matrix}&\text{entry magnitude}&\text{row or column norm}\\ \hline
 \Gamma^2&1& n^{v_*}/\alpha\\
 Q&1/\alpha& n^{v_*}/\alpha^2\\
 \Gamma Q& n^{v_*}/\alpha^2&n^{2v_*}/\alpha^3
\end{array}
\]
Indeed $\Gamma$ has row norms $\lesssim_*1$,
$Q_{uu}\lesssim_*1/\alpha$, and
$\|Qe_u\|^2\le\|Q\|Q_{uu}$. Multiplication by $\Gamma$ or $Q$
gives the remaining estimates. Each matrix has zero row and
column sums. If $b_{\rm ent},b_{\rm row}$ are the two bounds in one row of
the table, omitting $O(b)$ partners costs
$\lesssim_*\sqrt b b_{\rm row}/\ell_0$ in the signed mean of the swap
term and its second moment is $\lesssim_* b_{\rm row}^2/\ell_0$.
The coefficient error has cumulative mean in absolute value
$\lesssim_* X_b$, where
\[
 X_b=\sqrt b+b B_{\rm up}+b/\sqrt{\ell_0}.
\]
This follows from \eqref{prefix-clean} and the averaged row
bounds. For $T$ the terms outside the $\Gamma Q$ contraction
cost $\lesssim_*1/\alpha$ per step. For $X=L_1,L_0,T$, respectively, use the
corresponding row of the table. Write $\E_t$ for expectation
over the partner at step $t$, and $\Delta^{(t)} X$ for that step's
increment. We have
\begin{align*}
 \sum_t|\E_t\Delta^{(t)} X|&\lesssim_* b^{3/2}b_{\rm row}/\ell_0+
                            b_{\rm ent} X_b+b\, b_{\rm out},\\
 \sum_t\E_t(\Delta^{(t)} X)^2&\lesssim_* f_b b_{\rm row}^2+
                         b(b_{\rm ent}^2+b_{\rm out}^2),
\end{align*}
where $b_{\rm out}=0$ for the trace errors and $b_{\rm out}=1/\alpha$ for $T$.
After division by $S_{\rm tr,1},S_{\rm tr,0},S_T$ and their squares, respectively,
all bounds have power savings. For example the first mean
term for $T$ costs at most
$n^{2v_*+\theta}b^{3/2}/(\ell_0^2\alpha_*^2)$ up to
$n^{o(1)}$ factors, and the $b_{\rm ent}X_b$ term costs at most
$n^{v_*+\theta}X_b/(\ell_0\alpha_*)$. Both decay by a power
for sufficiently small $\theta$. Expansion of $1+X^2/b_0^2$
for a tracked scalar $X$ at scale $b_0$ bounds the sum of excess
multipliers by twice the normalized mean budget plus the
normalized second moment budget.

\paragraph{The size of a single jump.}
On the old axes put
\[
 H_P=(H_0^{-1}+\pairmat^\top P\pairmat-B^{-1})^{-1},\qquad
 T_P=I-P\pairmat H_P\pairmat^\top,\qquad
 \mathcal R=[P\pairmat H_P\pairmat^\top P]_{\ge L}.
\]
Brackets retain the indicated degrees in the formal variable $h$.
By \ot{(4.1), (6.4)} the new error on those axes is
\[
 T_P(E-E\pairmat H\pairmat^\top E)T_P^\top-\mathcal R.
\]
In the linear term, replacing output $i$ by a selected stub $x$
has coefficient $-\sum_{y\in\{u,v\}}p_i(y)(H_P)_{yx}$.
If the replacement does not decrease the level, its coefficient
is at most $n^{-20\rho}$ eventually. Indeed a surviving clean
stub remains farther than $R_0$ from each selected vertex, since
reaching a previous cleanup edge would first require reaching
another initially unresolved stub. For a bad stub the only
possible nondecreasing replacement is a bad first stub $u$.
The outer entry at the clean $v$ is small by separation and
$(H_P)_{uu}$ is small by the pure swap approximation, since
the deviation of the selected block is at most
$n^{-.001a+o(1)}$ by Lemma~\ref{paths}. Vertex replacements
always decrease the level.

Consequently the old-axis jump for a surviving entry is bounded
up to $n^{o(1)}$ factors by
\[
 \mathbf1_{\{k>0\}} B_{\max(k-1,0)}
 + n^{-20\rho}B_{\rm up}+B_{\rm up}^2
 +n^{.30a}/\sqrt{\ell_0}.
\]
The last term bounds $\mathcal R$. Even on axes about to be
removed, the updated error is $O(B_{\rm up})$ by the same
identity without the level improvement and the bounded outer
entries. Recentring a surviving stub replaces $\xi_x$ by
$\xi_x+(\xi_u+\xi_v)/(\ell-2)$ and costs $O(B_{\rm up}/\ell)$.
It follows that $|\Delta E_{ij}|/B_k\le n^{-2\rho}$. The total
number of special steps for this entry is $n^{\rho+o(1)}$ at
most, since all responsible stubs lie in the two balls in the
terminal graph of the prefix. This proves the comparator claims.

\paragraph{Decomposition for averaged estimates.}
We now bound the signed means and squares of the same jumps.
On the old axes the increment has the form
\begin{equation}\label{decomp-clean}
 Z_{ij}+h^2 w_i(u)w_j(u) E_{vv}+\mathcal R^{\rm cl}_{ij}.
\end{equation}
Here $Z_{ij}$ is the sum, over $(x,y)=(u,v),(v,u)$, of
\[
 \sigma h\big(p_i(x)\varepsilon_j(y)+\varepsilon_i(x)p_j(y)+\varepsilon_i(x)\varepsilon_j(y)\big)
       +[\sigma h p_i(x)p_j(y)]_{\ge L}.
\]
Put $D_{\rm err}=B_{\rm up}^2+\ell_0^{-1}$. The remainder satisfies
\begin{align*}
 |\mathcal R^{\rm cl}_{ij}|\lesssim_*{}&
 \mathfrak a_i(u)\mathfrak a_j(u)(\jmath_v+\chi_{uv}+D_{\rm err})\\
 &+\mathfrak a_i(v)\mathfrak a_j(v)(\jmath_u+\chi_{uv}+B_{\rm up})\\
 &+(\mathfrak a_i(u)\mathfrak a_j(v)+\mathfrak a_i(v)\mathfrak a_j(u))
              (\chi_{uv}+\jmath_u\jmath_v+B_{\rm up}).
\end{align*}
To verify this grouping from \ot{Lemma 6.4}, subtract the numerical
updates, first changing the outer entries and then using
$H_P-H=H_P\pairmat^\top E\pairmat H$ with $W$ on the outside.
Expand both coefficients about $-\sigma hF$. A correction in
$H_0$ costs $O(1/\ell)$, a cross entry costs $\chi_{uv}$ and
two intermediate errors cost $B_{\rm up}^2$. In a pure swap
product with two outers at $u$, both the first and last
intermediate positions touch $v$. Thus with only diagonal
path factors and at most one intermediate error, a factor
$\jmath_v$ occurs unless the sole intermediate factor is
$E_{vv}$. The latter gives the displayed $h^2$ term.
For two outers at $v$ interchange the roles and bound
$|E_{uu}|$ by $B_{\rm up}$. With distinct outers and only
diagonal path factors, a nonempty product must visit both
endpoints. An intermediate error in this case costs $B_{\rm up}$.
The zero-intermediate pure terms are exactly $Z_{ij}$.
The formal tail has the same classification because imposing
the degree restriction can only reduce absolute coefficient sums.
The remaining factors sum geometrically because the two-by-two
intermediate majorants are power-small on allowed pairs, and
marking at most two positions costs at most a quadratic factor
in the length. Thus these estimates have no iterated dependence
on $d$.

\paragraph{The surviving diagonal sum.}
With $u$ fixed let $m_x=\E[\Delta E_{xx}\mathbf1_{\{x\ {\rm survives}\}}]$
for $x\ne u$, put $m_u=0$, and set
$V=\E\sum_{x\ {\rm survives}}(\Delta E_{xx})^2$.
As in \ot{(6.3)},
\[
 \E T_S'\le T_S+2\sqrt{T_S}\,\|m\|+V .
\]
We claim that under the provisional bound $T_S\le n^\eta$,
\[
                  \sum_t\|m^t\|+\sum_t V^t\lesssim_*1 .
\]
In computing the vector of means we may first include $v=x$
on the old axes, then remove it and recenter. This costs
$O(B_{\rm up}/\sqrt{\ell_0})$ in norm per step by the old-axis
bound. We may always discard the coordinate $x=u$.

For $Z_{xx}$ every full partner sum vanishes by centering,
coefficient by coefficient for the tail. The omitted $O(b)$
terms give a vector norm
$\lesssim_*(b B_{\rm up}+\sqrt b)/\ell_0$.
Indeed a random error row has omitted sum $O(b B_{\rm up})$,
and each omitted signed path column sum has norm
$\lesssim_*\sqrt b$ by the coefficient operator bound in
Lemma~\ref{paths} and $\|\Xi\|^2\le d$. The factors at $u$
have bounded supremum and Euclidean norm up to $n^{o(1)}$ factors.
The single opposite diagonal in \eqref{decomp-clean} costs
\[
 n^{o(1)}\frac{n^{.09a}/\alpha_*+Q_{\rm path}
                          +\sqrt{b n^\eta}}{\ell_0}.
\]
Indeed $\sum_v E_{vv}=L_1+(\ell-1)-\Tr(\Xi^\top P\Xi)$,
and the last two terms together cost $\lesssim_*Q_{\rm path}$
by the return and centering bounds. Cauchy--Schwarz controls the
omitted diagonal sum.

The three lines of the remainder bound give in total
\[
 n^{o(1)}\left(Q_{\rm path}/\ell_0+D_{\rm err}
       +(\jmath_u+B_{\rm up})/\sqrt{\ell_0}+\ell_0^{-1}\right).
\]
For the first line use the first-power sums of the majorants.
For the second, apply the matrix $(\mathfrak a_x(v)^2)_{xv}$ to the
constant vector or to $(\chi_{uv})_v$ before dividing by the
partner count. For the last, take the dot product in $v$ first
and then use the norm of the fixed column. All mean bounds
are summable by \eqref{prefix-clean} and the scale comparisons,
in particular $f_b n^{.09a}/\alpha_*=o(1)$ and
$b^{3/2} n^{\eta/2}/\ell_0=o(1)$.

For squares the corresponding bound per step is
\[
 V\lesssim_* (1+n^\eta)/\ell_0+D_{\rm err}^2
                     +\jmath_u^2+B_{\rm up}^2 .
\]
In fact distinct outers cost $\lesssim_*1/\ell_0$ by averaging
the random outer square first, also for $Z_{xx}$. Two fixed
outers use the fourth sum of their column and the averaged
squares of $\jmath_v,\chi_{uv},E_{vv}$. Two random outers use
the fourth sum for each $v$, then the cross-row square sum.
Recentring adds at most $O(B_{\rm up}^2/\ell_0)$ up to a constant
in the square inequality. This proves the claim since
$f_b n^\eta+bB_{\rm up}^2=o(1)$. The excess multipliers for
$1+T_S/n^{\eta/2}$ thus sum to $o(1)$, using
$2x\le 1+x^2$ for $x=\sqrt{T_S}/n^{\eta/4}$.

\paragraph{Individual entries on ordinary steps.}
Fix $i,j$ while alive. Use conditional expectations given
ordinary survival at every step where this is possible. The
partner set still omits $O(b)$ stubs. The sum of the absolute
conditional means of $Z_{ij}$ is
\[
 n^{o(1)}\frac{b^{3/2}B_{\rm up}+b^2B_{\rm up}^2+b}{\ell_0}.
\]
For a random error factor the omitted sum costs $O(bB_{\rm up})$.
For a random path factor it costs $\lesssim_*\sqrt b$ by its
row norm. The prescribed path factors sum to $\lesssim_*\sqrt b$
by \eqref{prefix-clean}, and the prescribed errors to at most
$bB_{\rm up}$. These estimates include the tail, using full
cancellation at each degree before bounding the omitted terms.

For the remaining terms and recentering the cumulative bound is
\[
 n^{o(1)}\left(\sqrt{n^\eta/\ell_0}+Q_{\rm path}/\ell_0+D_{\rm err}
    +f_b+\sqrt b/\ell_0+B_{\rm up}\sqrt{f_b}+f_bB_{\rm up}\right).
\]
Indeed the product of two prescribed outers sums to
$\lesssim_*1$. Use the absolute diagonal mean
$\lesssim_*\sqrt{n^\eta/\ell_0}$ and the same first-power
bounds as above. Two random outers have average product
$\lesssim_*1/\ell_0$. For distinct outers the dot product of
the random row with either $\chi_{u\cdot}$ or $(\jmath_v)_v$
costs $\lesssim_*1$ before division by the partner count.
The $B_{\rm up}$ term instead uses a row sum
$\lesssim_*\sqrt{\ell_0}$. This accounts for each term.

The cumulative conditional second moment is bounded by
\[
 n^{o(1)}\left((1+n^\eta)/\ell_0+D_{\rm err}^2
             + f_b B_{\rm up}^2+b Q_{\rm path}^2/\ell_0^3\right).
\]
For distinct outers, average the random square and use
\eqref{prefix-clean} on the other. Two prescribed outers
use the same estimate as for $V$, now summing the squared
outer product along the prefix. With two random outers the
average of the squared product is $\lesssim_*1/\ell_0$,
so the factors $\jmath_u^2+B_{\rm up}^2$ cost in total
$\lesssim_*1/\ell_0+f_b B_{\rm up}^2$.

For the remaining cross factor with two random outers, the
uniform part of $\chi_{uv}$ gives the last term in the bound.
Write $\chi^{t,{\rm act}}_{u_t v}$ for its actual part.
Bounding one outer by its supremum, the numerator before
division by the partner count is bounded up to $n^{o(1)}$ factors by
\[
 \sum_v\sum_{t:\ v\ {\rm eligible}}
       \big(A_i^t(v)^2+B_{\rm up}^2\big)
                (\chi^{t,{\rm act}}_{u_t v})^2 .
\]
Dominate $A_i^t(v)$ by the terminal actual row plus the uniform
bound. This envelope has squared sum $\lesssim_*1$ over the
initial stubs. For each $v$ the actual cross squares sum to
$\lesssim_*1$ over $t$ by the proof of \eqref{prefix-clean}.
For the $B_{\rm up}^2$ term sum first over $v$ at each step,
giving $\lesssim_*b B_{\rm up}^2$. This proves the second
moment bound.

Both mean bounds divided by $B_{\rm c}$ and the square bound
divided by $B_{\rm c}^2$ are at most $n^{-\delta}$ for some
absolute $\delta>0$ and sufficiently small $\eta$. Besides
the comparisons above, use
\[
 \frac{Q_{\rm path}}{\ell_0 B_{\rm c}}=n^{-.64a+o(1)},\qquad
 \frac{bQ_{\rm path}^2}{\ell_0^3B_{\rm c}^2}
       =n^{-1/3-1.085a+o(1)},\qquad
 B_{\rm up}/B_{\rm c}=2n^{16\rho}.
\]
This verifies the uniform version of \ot{(6.5)}.

\paragraph{Extraction.}
Choose $0<\zeta_{\rm cl}<\min(2\rho,\delta/2)$ and then $p$ even
with $3/p<\zeta_{\rm cl}$. The discounted choice inequality applies to
the ordinary branches. The special branches never increase the
entry statistics and death sets them to zero. The conditional
budgets just proved include steps where ordinary survival was
possible but a different branch was selected. Thus the discounts
are bounded along the actual history. For induction, first
extract the structural bounds for the chosen prefix from their
own statistics. The preceding estimates then bound the discounts
for that prefix using only the analytic hypotheses before each
step.

The initial total is $n^{o(1)}$ by \eqref{earlytrace}, the
incoming diagonal bound and $d_m=o(B_{\rm c})$. Extraction gives
entry excess $n^{-\zeta_{\rm cl}+(2+o(1))/p}=o(1)$ and hence the claimed
caps. The scalar statistics lose at most $n^{o(1)}$, so their
intermediate scales give the common trace bounds and
$T_S\le n^\eta$. Finally \eqref{Tlower} and
$\ell_0/(n\alpha_*)=o(1)$ give
$T_{\rm in}\ge(1-o(1))n^{-\theta/2}\ell_0/\alpha$ at primaries.
The change is at most $n^{o(1)}S_T=o(T_{\rm in})$.
This proves the lower bound and closes the simultaneous induction.
\end{proof}

\subsection{A reference for all subsequent matchings}

\begin{lemma}[Reference estimates]\label{smooth}
At separation let $S_0$ be the unresolved set and $V_0$ the
isometry from its contrast space (the vectors with sum zero)
to the vertex space that places their coordinates at the
corresponding distinct vertices. There is a fixed even
piecewise polynomial $\varphi$ with rational coefficients and
rational breakpoints, taking values in $[0,1]$, equal to one
on $|x|\le1-.03a$ and zero on $|x|\ge1$, with the following
properties. Put
\[
 \bp_0=\sum_{0\le j<L}\varphi(j/L)(\sigma h)^jN_j
 \qquad\text{on }\one^\perp .
\]
Continue $\bp_0$ by the same update \eqref{exposure} as $W$,
using the aggregate formula below also for a complete matching.
Write $\bp$ for this reference and $\widehat D=\Xi^\top\bp\Xi-\Pi_\ell$
when stubs remain. Uniformly over partial matchings and the closed
interval spanned by the primary parameters,
\[
 \|\widehat D\|\le C/R_0=o(1),\qquad
 \Xi^\top\bp e_i=c_i\Pi_\ell e_{\iota(i)}+\tau_i,\qquad
 |c_i|\le1,\quad \|\tau_i\|\le n^{-r_P},\quad r_P=.001a .
\]
Here $\iota(i)$ is fixed at separation. It is the unique stub,
if any, reached from vertex $i$ by an actual nonbacktracking
walk of length $j<\lfloor R_0/4\rfloor$, and $c_i=(\sigma h)^j$.
Omit the coordinate term if no such walk exists or if the stub
has since been resolved. Each row of $\widehat D$ has norm at
most $n^{-r_P}$. In addition, each continuation has the form
\begin{equation}\label{aggregate}
 \bp=\bp_0-\bp_0V_0 H_{\rm mat}V_0^\top\bp_0,\qquad
 \|H_{\rm mat}\|\le 2,
\end{equation}
with $H_{\rm mat}$ as determined in the proof.
\end{lemma}
\begin{proof}
At separation $\D=V_0V_0^\top$. We first prove the row
and operator estimates there. A single inverse identity
then handles all continuations.

\paragraph{Rows.}
The change from $P$ to $\bp_0$ in each entry is at most
$n^{.32a}/\sqrt{\ell_0}$ by Lemma~\ref{paths}, since
$q^{-(1-.03a)L/2}=n^{.29a+.03a(2/3-.43a)/2+o(1)}/\sqrt{\ell_0}$.
Put $t_0=\lfloor R_0/4\rfloor$. Two walks of length below $t_0$
to the boundary would give a prohibited path or return after
cancellation of their common segment. For lengths $t_0\le j<L$
each prefix of length $j-t_0$ has at most one possible endpoint
on the boundary and boundedly many suffixes. Thus there are
$O(dq^{j-t_0})$ actual walks to the boundary at length $j$.
Bounded endpoint multiplicity and Cauchy--Schwarz over lengths
give a squared row bound $n^{o(1)}q^{-t_0}=n^{-.01a+o(1)}$
for this part. The virtual and centering terms have norm at most
$n^{o(1)}q^{L/2}/\sqrt{\ell_0}$.

\paragraph{Moments and the operator bound.}
Since $R_0$ may tend to infinity slowly, the coefficient in
$C/R_0$ must be absolute. We give the details of the argument
in \ot{Lemma 7.2}. On the initial contrast space introduce
the formal series in a variable $y$,
\[
 R_{\rm reg}(y)=V_0^\top(I-\sigma y A_e+qy^2I)^{-1}V_0,
 \qquad D_{\rm gen}(y)=V_0^\top W(y)V_0-I ,
\]
where $W(y)$ is the path series at the stop. Separation gives
$D_{\rm gen}(y)=O(y^{R_0+1})$. Indeed a first virtual traversal
would have to be the first step, and its arrival stub is then
excluded. Any further traversal ending on the boundary requires
a positive actual segment between boundary vertices. The single
averaging step vanishes on contrasts. By eliminating $V_0V_0^\top$
in the pencil,
\begin{align*}
 D_{\rm gen}(y)
 &= (R_{\rm reg}(y)-I)(I-y^2R_{\rm reg}(y))^{-1}\\
 &=\sum_{j\ge1}y^{2j-2}(1-y^2)^{-j}(R_{\rm reg}(y)-I)^j .
\end{align*}
It follows that $R_{\rm reg}-I$ also vanishes through degree $R_0$.
For a unit contrast the spectral measure of $\sigma A_e/(2\sqrt q)$
at its image assigns to each eigenvalue the squared norm of the
corresponding orthogonal projection of that image. This probability
measure integrates the Chebyshev polynomials of the second kind
$\mathsf U_j(\cos\vartheta)=\sin((j+1)\vartheta)/\sin\vartheta$
to zero for $1\le j\le R_0$. Indeed
$\sum_{j\ge0}z^j\mathsf U_j(x)=(1-2xz+z^2)^{-1}$
by the sine recurrence, and here $z=\sqrt q\,y$.
The same moments are obtained from the density
$2\sqrt{1-x^2}/\pi$ on $[-1,1]$, by sine orthogonality. Positivity
at $h_*$ for both signs confines the support to an enlargement
of $[-1,1]$ by $O(e/\sqrt q)$.

The squared kernel $(\sum_{j=0}^m(j+1)\mathsf U_j)^2$ with $2m\le R_0$
has integral $O((m+1)^3)$ and is at least $c_1(m+1)^6$
within angular distance $c_2/(m+1)$ of the positive edge,
including the exterior, for small absolute $c_1,c_2>0$. Reflection gives the negative edge.
Indeed the integral equals
$\sum_{j=0}^m(j+1)^2$ and the lower bound follows from the sine
formula, or its hyperbolic continuation. Taking $m+1$ comparable
to $1/u$ gives mass $O(u^3)$ within angular distance $u$ of
either edge, including exterior points, for $C/R_0\le u\le1$.
The part within angular distance $C/R_0$ therefore has
mass $O(R_0^{-3})$. For $R_{\rm reg}-I$ multiply coefficient $j$ by $\psi(j/L)$.
Here $\psi$ is a fixed smooth function with compact support
in $(0,2)$, vanishing for $j\le R_0/2$ and equal to one for
$R_0<j\le L$ for all sufficiently large $n$. Such a choice
exists since $R_0/L$ has a strictly positive limit less than
one. This preserves every relevant coefficient. Multiply the
$j$th term at $y=h$ by $\exp(\mathrm i \xi j/L)$ for real
frequency $\xi$. The resulting kernel is a weighted sum of $\mathsf U_j$.
At interior points write the spectral variable as
$\cos\vartheta$, $0\le\vartheta\le\pi$.
On this support, writing $x=h\sqrt q$, the factors
$(L|\log x|)^k x^j$ are bounded uniformly for each fixed $k$.
Summation by parts of order $J_0>3$ bounds the kernel by
\[
 C L^2(1+|\xi|)^{J_0}(1+L\min(\vartheta,\pi-\vartheta))^{-J_0}
\]
at angular variable $\vartheta$ and Fourier parameter $\xi$.
The constants are uniform because $L/R_0$ stays in a fixed
compact interval, $|h\sqrt q|\le1$ and
$L\sqrt{e/\sqrt q}=o(1)$ for the exterior. Integration in dyadic
edge intervals gives $C(1+|\xi|)^{J_0}/R_0$.
Indeed the scalar weight has $J_0$th difference of $\ell^1$ norm
$O(L^{1-J_0}(1+|\xi|)^{J_0})$ by differentiation. In the sine
formula use this bound when the angular distance is at least
$1/L$ and $|\mathsf U_j|\le j+1$ for interior points nearer an
endpoint. For exterior points the hyperbolic sine formula
gives $|\mathsf U_j|=O(j+1)$ since $j\sqrt{e/\sqrt q}=o(1)$. The
successive angular bins double in width, so their bounds form
a summable series with ratio $2^{3-J_0}$. The same argument holds
for complex unit contrasts, and polarization bounds the operator
norm by twice the supremum of the absolute quadratic forms.

Only $j\le L/(R_0+1)$ terms of the last formal expansion contribute.
Fix integers $J_0>3$ and $J_*> \sup L/(R_0+1)$ over all sufficiently
large indices, using the fixed limiting ratio. The scalar factor
$y^{2j-2}(1-y^2)^{-j}$ has bounded absolute series sum for
$|y|\le1/\sqrt2$ and $j\le J_*$. Fourier inversion applies the
taper to the \emph{total} degree. More explicitly, write
$\widehat\varphi(\xi)=\int_{\mathbb R}\varphi(x)e^{-\mathrm i x\xi}\,dx$
where $\mathrm i^2=-1$. Inserting
\[
 \varphi(k/L)=\frac1{2\pi}\int_{\mathbb R}
      \widehat\varphi(\xi)e^{\mathrm i k\xi/L}\,d\xi
\]
uses the same frequency in all factors and in the scalar series.
Take $\varphi\in C^{J_0 J_*+2}$, using the integrated polynomial
described in Section~\ref{assembly}. Integration by parts shows
that $\widehat\varphi$ is absolutely integrable against
$(1+|\xi|)^{J_0J_*}$. The inserted cutoff and absolute convergence
of the scalar series justify the interchange. The $j$th term
has norm $O(R_0^{-j})$, proving the stop estimate.

\paragraph{Continuation.}
Let $P_{\rm mat}$ exchange matched stubs and average on the
remaining ones, restricted to the initial contrasts, with no
averaging block after completion. Let $Q_{\rm rem}$ be the
orthogonal projection onto the contrasts on the remaining
coordinates, extended by zero. Then
$P_{\rm mat}^2=I-Q_{\rm rem}$ and $Q_{\rm rem}P_{\rm mat}=0$.
In particular the change of precision from separation is
\[
 V_0(hP_{\rm mat}^2-\sigma P_{\rm mat})V_0^\top.
\]
Indeed the first term records the loss of unresolved contrasts,
and the second replaces the averaging on the entire initial set
by the current pairing and averaging. On the range of $P_{\rm mat}$
the eigenvalues are $\pm1$. With
$\widehat D_0=V_0^\top\bp_0V_0-I$ the same two scalar inversions
as in \eqref{exposure} give \eqref{aggregate} with
\[
 H_{\rm id}=-\sigma hP_{\rm mat},\qquad
 H_{\rm mat}=H_{\rm id}(I+\widehat D_0 H_{\rm id})^{-1}.
\]
The formula extends the coefficient by zero on the kernel of
$P_{\rm mat}$. It uses no inverse of $\bp_0$. Successive updates
agree with this expression by the identity
$(I+XB)^{-1}X=X(I+BX)^{-1}$ and the additivity of the changes
of precision. The inverse displayed above has norm at most two
since $\|\widehat D_0\|=O(1/R_0)$.
Projecting \eqref{aggregate} onto the remaining contrasts gives
\[
 Q_{\rm rem}(\widehat D_0-\widehat D_0 H_{\rm mat}\widehat D_0)
 Q_{\rm rem}
\]
for the compressed error, since $H_{\rm mat}Q_{\rm rem}=0$.
This gives the operator bound, and subtracting the average of
the remaining rows costs at most twice the maximum row norm.

For a vertex $i$ put $b_i=V_0^\top\bp_0e_i$. The continued row,
written as a column on surviving coordinates, is
$Q_{\rm rem}(I+\widehat D_0H_{\rm id})^{-1}b_i$.
Indeed $Q_{\rm rem}H_{\rm mat}=0$ in \eqref{aggregate}.
The map $P_{\rm mat}$ sends a centered coordinate to a centered
partner or an average of centered coordinates. The initial bound
on the row norms of $\widehat D_0$ therefore bounds every column
of $\widehat D_0 H_{\rm id}$ by $n^{-.005a+o(1)}$.
Applying the inverse to the short coordinate changes it by at
most twice this bound. Its projection vanishes if the stub has
been resolved. The initial tail has norm $n^{-.005a+o(1)}$ or
less, leaving room for $r_P=.001a$.
\end{proof}

\section{Uniform growth coefficients at the boundary}\label{boundary}

\begin{proposition}\label{boundaryprop}
Starting from Proposition~\ref{cleanup}, one can choose the remaining
pairs deterministically while keeping both signed precisions positive
at every primary. Let $W_{\rm fin}$ and $\bp_{\rm fin}$ denote the
final resolvent and the continued reference. For sufficiently small
absolute $g=r>0$, let $\ell_2$ be an even integer nearest to
$\ell_0 n^{-g-r}$. At every primary and for both signs,
\begin{equation}\label{comp}
 \max_{i,j}|(W_{\rm fin}-\bp_{\rm fin})_{ij}|
       =O(B_B),\qquad B_B=n^{.40a}/\sqrt{\ell_2}=o(\sqrt e).
\end{equation}
\end{proposition}

\begin{proof}
We use the two phases of \ot{Section 7}. In phase A we multiply
the boundary matrices by $h$. This gives absolute constants in the
three estimates that incur a factor $1+C/\ell$ per step. We end this
phase as soon as the rows have become small. In phase B the small
rows allow us to work in the original scale without accumulating
such a factor. We first give the choice rule and deduce the result
from three claims. We then prove the claims.

\paragraph{Coordinates and updates.}
Fix a primary parameter and a sign. Put $E=W-\bp$, $D=\Xi^\top W\Xi-\Pi_\ell$.
Use a scale $\lambda=h$ in phase A and $\lambda=1$ in phase B.
Write
\[
 U=\lambda D,\quad \widehat U=\lambda\widehat D,\quad
 \bar E=\lambda E,\qquad \kappa=h/\lambda .
\]
Our labels are vertices $i$ and ordered contrasts $f=e_x-e_y$
of distinct surviving stubs, represented in vertex space by
$C_S f$. A contrast dies as soon as either stub is selected.
For each label let $w_i$ be $\lambda\Xi^\top W$ applied to its
vertex representative, and let $\widehat w_i$ use $\bp$ instead.
The rows to be controlled, written as columns, are
\[
 r_i=w_i-\lambda c_i\Pi_\ell e_{\iota(i)}
 \quad\text{for a vertex},\qquad
 r_f=Uf=w_f-\lambda f\quad\text{for a contrast}.
\]
The short term for a vertex is omitted as in Lemma~\ref{smooth}.
All these columns in stub space are centered. Each centered coordinate is the
average of its contrasts with all coordinates, including the zero
contrast. Thus a bound $b_*$ on all label entries of $\bar E$
bounds every coordinate of $w_i-\widehat w_i$ and every entry of
$U-\widehat U$ by $b_*$.

For the conditional averages take $p=(u,v)$ uniformly among
ordered pairs of distinct stubs. Let $I_p=[e_u,e_v]$,
$A_p=I_p^\top U I_p$, and set
\[
 V_{\rm id}=-\sigma\kappa FB,\qquad V=(V_{\rm id}^{-1}+A_p)^{-1},
 \qquad Q_p=\Pi_\ell-\Pi_\ell I_p B I_p^\top\Pi_\ell .
\]
Here $B$ and $F$ are the $2\times2$ matrices in \eqref{exposure}.
The projection $Q_p$ extends the new contrast projection by zero
on the two removed coordinates, since
$I_p^\top\Pi_\ell I_p=B^{-1}$. Use hats for the reference update.
For a stub column $x$ abbreviate $I_p^\top x$ by $x_p$.
For surviving labels, \eqref{exposure} with $H=\lambda V$ gives
\begin{align}
 U'&=Q_p(U-U I_p V I_p^\top U)Q_p,\label{uu}\\
 w'_i&=Q_p(w_i-U I_p V (w_i)_p),\label{ww}\\
 \Delta\bar E_{ij}
   &=-(w_i)_p^\top V(w_j)_p
       +(\widehat w_i)_p^\top\widehat V(\widehat w_j)_p .
       \label{ee}
\end{align}
Indeed $Q_p\Pi_\ell I_p=0$, and the fixed vertex representatives
of surviving labels do not change.

For a row or an entry, call a surviving transition ordinary if no
short coordinate of its vertex labels is selected. Conditioning on
this event simply excludes at most four coordinates from the pair.
Each vertex can lose its short coordinate only once.
Write
\[
 X=\Tr U^2,\quad Y=\Tr U,\quad T_U=\sum_x U_{xx}^2,\quad
 Z_U=\|U\|,\qquad u_\ell=X/(\ell-1).
\]
A hat on any of these quantities, or on a row $r_i$,
means that the reference is used in place of $W$.

\paragraph{Bounds for the two phases.}
Put $\eps=n^{-r_P/2}$ and $\zeta=r_P/100$, using $r_P$ from
Lemma~\ref{smooth}. Take $g=r$ sufficiently small compared with
$\zeta$, then $\theta<g$ in Proposition~\ref{cleanup}. Fix
$0<\eta<r/100$. In phase A, from $\ell_0$ to $\ell_2$, choose
a positive rational $\delta_0\sim n^{-g}$ and put
\[
 \bar u_\ell=\frac{\ell}{\ell+\delta_0\ell_0},\qquad
 d_\ell=1-\bar u_\ell,\qquad
 \omega_{\ell_0}=1,\quad
 \omega_{\ell-2}=\omega_\ell(1-d_\ell/\ell).
\]
Summing logarithms gives
$\log\omega_\ell=\tfrac12\log(\bar u_\ell/\bar u_{\ell_0})
+O(1/\ell)$, by integrating
$(1-x/(x+\delta_0\ell_0))/x=1/x-1/(x+\delta_0\ell_0)$. Hence
$\omega_{\ell_2}\asymp n^{-r/2}$. The bounds to maintain are
\begin{align*}
 Z_U&\le\sqrt\ell\, n^{-.1a},&
 |Y|+|\widehat Y|&\le 2\sqrt{\ell_0}\,n^{-.04a},&
 u_\ell&\le\bar u_\ell+n^{-2g},\\
 T_U+\widehat T_U&\le n^{\eta/3},&
 \|r_i\|^2&\le C_i\omega_\ell,&
 |\bar E_{ij}|&\le C_{ij}B_A,\qquad B_A=n^{.38a}/\sqrt{\ell_2}.
\end{align*}
The constants $C_i,C_{ij}$ are absolute upper bounds chosen by
label type below. A contrast label uses the subscript $f$. In phase B stop at the even integer $\ell_3$ nearest to
$n^{r_P/2}$. Require $T_U+\widehat T_U\le n^\eta$ and
\[
 \|r_f\|^2\le C_f G_S,\quad \|r_i\|^2\le C_i G_V
 \ \text{for vertices }i,\quad
 |\bar E_{ij}|\le C_{ij}B_B,\qquad
 G_S=n^{-r/4},\qquad G_V=n^{-r/8}.
\]
In either phase the bounds on $Ue_x$ follow by averaging contrasts.
The corresponding reference bounds follow from Lemma~\ref{smooth}.
In particular all row norms of $U,\widehat U$ are bounded absolutely.
The entry bounds and that lemma give
$\max_{x,y}|U_{xy}|+\max_{i,x}|r_i(x)|=O(\eps)$,
also with hats. Thus $\|V\|,\|\widehat V\|\le3$ eventually.
The pair perturbation in \eqref{exposure} is $A_p/\lambda=o(1)$
since $h^{-1}=n^{o(1)}$. Every candidate therefore preserves positivity.

We check the start of phase A. Equation \eqref{energy} bounds
$h^2\|\Xi^\top W f_i\|^2$ for vertices and centered stubs by
$(1+h^2)\|f_i\|^2+o(1)$, where $f_i$ is the corresponding
projected vector. Subtracting the short term and taking differences
gives absolute initial bounds for all rows. By \eqref{average},
\[
 u_{\ell_0}=1-\frac{\alpha T+2h^2L_1}{\ell_0-1}
                  +O(n^{-\delta}+\ell_0^{-1})
          \le 1-\tfrac13 n^{-\theta}.
\]
Here $T$ is the trace from Section~\ref{traces}. The last inequality
uses Proposition~\ref{cleanup}, $\ell_0/(n\alpha_*)=o(1)$ and
sufficiently small $\theta$. Also $|Y|\le n^{.09a}/\alpha_*$.
The first and second return bounds from Lemma~\ref{paths} give
$|\widehat Y|\le n^{o(1)}q^{L/2}$ and
$T_U+\widehat T_U\le n^{\eta/8}$, taking the incoming diagonal
loss below $\eta/10$. Indeed the virtual and centering terms cost
$n^{o(1)}q^{L/2}/\ell_0$ per diagonal, and the actual return
majorant applies to both truncations. Changing the truncation costs
at most $n^{.32a}/\sqrt{\ell_0}$ per vertex entry by
Lemma~\ref{smooth} and its proof. Thus all initial entries are
$o(B_A)$, including differences of vertex entries.

\paragraph{Three claims.}
The following estimates apply at every state satisfying the current
bounds. Constants in them are absolute. In the first claim expectations
are unrestricted. In the other two they are conditional on an ordinary
transition for the indicated label or pair of labels.

\emph{Claim 1.} In both phases
$\E T_U'\le T_U+C/\ell$, also with hats.
In phase A, with $S_8=\Tr U^8$,
\[
 \E S_8'\le(1+C/\ell)S_8+C,\qquad
 |\E\Delta Y|\le C(|Y|+1+Z_U+T_U)/\ell,\qquad
 \E(\Delta Y)^2\le C(1+Z_U^2+T_U)/\ell .
\]
The trace bounds also hold with hats. Furthermore in phase A,
\begin{equation}\label{drift}
 \E\Delta u_\ell\le-\frac2\ell u_\ell(1-u_\ell)
                     +\frac{n^{-8\zeta}}\ell,\qquad
 \E(\Delta u_\ell)^2\le\frac{n^{-8\zeta}}\ell ,
\end{equation}
where $\Delta u_\ell$ uses denominator $\ell-3$ at the next step.

\emph{Claim 2.} For $G=\|r_i\|^2$, in phase A
$\E\Delta G\le-3d_\ell G/(2\ell)+n^{-8\zeta}/\ell$.
In phase B the analogous bound is $-G/\ell$ plus
\[
 C\left(\frac{\eps^2}{\ell}+\frac1{\ell^2}
     +\mathbf1_{\{i\ {\rm vertex}\}}
       \frac{(\ell^{-1/2}+\sqrt{G_S})\sqrt{G_V}}{\ell}\right).
\]
In both phases $|\Delta G|\le C(\eps+\ell^{-1})$ and
\[
 \E(\Delta G)^2\le C\left(
 \frac{\eps^2G}\ell+\frac{Z_U^2G^2}{\ell^2}
 +\frac{(1+T_U)\eps^2 Z_U^2 G}{\ell^2}+\ell^{-2}\right).
\]

\emph{Claim 3.} Divide each ordinary entry increment in \eqref{ee}
by $B_A$ or $B_B$ according to the phase. Its supremum, the sum
of the absolute conditional means and the sum of the conditional
second moments are all power-small along any history within the bounds.

\paragraph{Deduction from the claims.}
Use the discounted choice rule of Section~\ref{setup}.
For the diagonal sums use one plus the sum divided by $n^{\eta/4}$
in phase A and by $n^{2\eta/3}$ in phase B. The additive costs
are summable after normalization. At the change of phase the factor
$h^{-2}=n^{o(1)}$ leaves ample room for the new normalization.

In phase A divide $S_8$ by $\ell_0(n^{v_*}/\alpha_*)^6$ and add
one. Its initial value is bounded by Lemma~\ref{local} since
$\|\Gamma\|\le\|S_h\|$ by the compression in its proof and $X=O(\ell_0)$.
The eighth root of the normalization divided by $\sqrt{\ell_0}$
is $n^{-.45a(6/8)+o(1)}$. For each trace use one plus its square
divided by $(\sqrt{\ell_0}n^{-.06a})^2$.
Claim 1 gives a multiplier at most $1+C/\ell$ for each of these
statistics. For the trace use $2|x|\le1+x^2$ after division by
the trace scale, which dominates $1+Z_U+T_U$.

For $u_\ell$ use one plus the squared positive excess over
$\bar u_\ell$ divided by $n^{-2\zeta}$. The comparator has the
leading drift in \eqref{drift} with error $O(\ell^{-2})$ by direct
subtraction. The function $x(1-x)$ has Lipschitz constant three
on $[0,2]$. Applying $(x+y)_+^2\le x_+^2+2x_+y+y^2$
and \eqref{drift} gives a multiplier at most $1+C/\ell$.
For each of the three types of statistic the inverse discount is
at most $n^{C'(g+r)+o(1)}$ for an absolute $C'$. Choosing $g=r$
so that $(1+C')(g+r)<\zeta/4$ proves all the phase A bounds for
these quantities, including the change from $\ell_0$ to $\ell_2$
in the norm bound.

Apply the excess rule to $G/\omega_\ell$ in phase A. The change
in $\omega_\ell$ leaves the homogeneous drift nonpositive.
The positive mean errors sum to $O(n^{-8\zeta+r/2}\log n)$.
The second moments sum to at most a constant times
\[
 (\eps^2 n^{r/2}+n^{-.2a}+n^{\eta-.2a}\eps^2 n^{r/2})\log n
       +n^r/\ell_2 ,
\]
including the change of denominator. At $\ell_2$ the unscaled
squared rows are $O(n^{-r/2+o(1)})$, and the unscaled entries are
$O(n^{.38a+o(1)}/\sqrt{\ell_2})$. Hence phase B starts strictly
inside its bounds. There divide $G$ by $G_S$ or $G_V$ as appropriate.
Using $Z_U^2\le C\ell G_S$ in Claim 2 gives cumulative second moments
bounded by
\[
 C(\eps^2/G_S+G_S+n^\eta\eps^2)\log n+C/(\ell_3G_S^2).
\]
The positive mean errors cost at most
$C(\eps^2/G_S+1/(\ell_3G_S)+
(\ell_3 G_V)^{-1/2}+\sqrt{G_S/G_V})\log n$.
All these bounds and the normalized ordinary jumps are power-small.
Claim 3 gives the same conclusions for each sign of an entry.

For each type of normalized row or entry choose the initial
excess threshold at least one above its initial upper bound.
Set the maintained cap one above the largest threshold used for
that type. Thus a power-small excess suffices at each ordinary
step. We specify the order of the exceptional enlargements
to avoid circular choices. When a short coordinate is removed,
\eqref{ww} increases the vertex tail norm by at most
$C\max_x\|Ue_x\|$, since $Q_p$ kills the selected coordinate.
The normalized squared tail can therefore be assigned a larger
absolute threshold after its one exceptional step. For entries
start with contrast pairs, then treat vertex--contrast pairs,
then vertex pairs. In \eqref{ee} a row difference at a selected
coordinate is an average of entries with one index fixed at the
label and the other given by a contrast. Also
\[
 V-\widehat V=-V(A_p-\widehat A_p)\widehat V
\]
uses only contrast pairs in the middle. For a vertex--contrast
entry the term involving a difference in the vertex row has a
factor $O(\eps)$ from the surviving contrast. All other terms
without a small factor use contrast pairs. For two vertices the
inputs use at most one vertex. Thus increasing thresholds in the
stated order by absolute amounts on each loss of a short coordinate
makes the exceptional excesses zero. Specifically, use an upper
bound on the normalized jump from the lower types plus two.
Any term from the same type has a factor $O(\eps)$ and hence
costs less than one after these finitely many constants are fixed. There are at most two such
losses per entry. These choices fix all constants independently
of $g,r$ and the moment orders. The excess rule with sufficiently
large fixed orders now gives all row and entry bounds simultaneously.
This proves the induction, subject to the claims.

At $\ell_3$ let $\|\cdot\|_1$ for matrices denote maximum absolute
column sum. Then $\|\widehat D\|_1\le\sqrt{\ell_3}n^{-r_P}$ and
$\|D-\widehat D\|_1=O(\ell_3 B_B)$, both $o(1)$.
Match the remaining stubs arbitrarily. In the aggregate formula
of Lemma~\ref{smooth} based at this last stop the ideal coefficient
is $-\sigma h$ times the exchange permutation on contrasts.
Its inverse there has least singular value $1/h$. Adding $D$
preserves its inertia, hence positivity by the same Schur complement
argument as in \eqref{exposure}. Extend the ideal coefficient by
zero on constants. It has bounded absolute column sums, so both
updated coefficients do too by the Neumann series. They are
symmetric. Their difference equals minus their product with
$D-\widehat D$ inserted between them, hence is entrywise $O(B_B)$.
The reference rows have bounded $\ell^1$ norms by
Lemma~\ref{smooth}. Each row difference has supremum $O(B_B)$
and $\ell^1$ norm $O(\ell_3 B_B)$. Expanding the aggregate
difference therefore costs $O(B_B+\ell_3 B_B^2)$ per entry.
This proves \eqref{comp} since
$B_B/\sqrt e=n^{-.175a+(g+r)/2+o(1)}$. All pairs are simple by
separation. It remains to verify the claims.

\paragraph{Two-coordinate calculations.}
Let $\mathcal I$ be the allowed coordinates after deleting $k\le4$ of
them, $N=|\mathcal I|=\ell-k$, and let $\E_{\mathcal I}$ denote the uniform ordered
distinct pair expectation there. For any columns $x,y$,
\[
 \E_{\mathcal I} x_p^\top V_{\rm id}y_p=
 \frac{-2\sigma\kappa}{N(N-1)(\ell-2)}
 \left((\ell-1)\sum_{i\in\mathcal I}x_i\sum_{j\in\mathcal I}y_j
                      -k\sum_{i\in\mathcal I}x_i y_i\right).
\]
This follows by summing diagonal and cross products separately.
For centered columns it vanishes when $k=0$ and otherwise costs
$O(\|x\|\|y\|/\ell^2)$ since the retained sums equal minus the
deleted sums.

Write $A_p=\left(\begin{smallmatrix}a_1&b_1\\ b_1&a_2\end{smallmatrix}\right)$
and $R_V=V-V_{\rm id}+V_{\rm id}A_p V_{\rm id}$. Then
\begin{align*}
 |(V-V_{\rm id})_{11}|&\le C(|a_2|+\ell^{-1}),&
 |(V-V_{\rm id})_{12}|&\le C(|b_1|+|a_1a_2|+\ell^{-1}),\\
 |(R_V)_{11}|&\le C(\eps |a_2|+\ell^{-1}),&
 |(R_V)_{12}|&\le C(\eps |b_1|+|a_1a_2|+\ell^{-1}).
\end{align*}
Indeed replacing $B$ by the identity costs $O(\ell^{-1})$ by
$V=(I+V_{\rm id}A_p)^{-1}V_{\rm id}$. The resulting first row is
\[
 \frac{(-\kappa^2a_2,-\sigma\kappa(1-\sigma\kappa b_1))}
 {(1-\sigma\kappa b_1)^2-\kappa^2a_1a_2}.
\]
Subtract the constant and linear terms, using
$\max |(A_p)_{ij}|=O(\eps)$. Exchanging coordinates gives the
second row. Consequently, with $x_{\mathcal I},y_{\mathcal I}$ denoting restrictions,
\begin{align}
 \E_{\mathcal I} |x_p^\top(V-V_{\rm id})y_p|
   &\le \frac{C(1+\sqrt{T_U})}{\ell^{3/2}}\|x_{\mathcal I}\|\|y_{\mathcal I}\|,\label{bcontract}\\
 \E_{\mathcal I} |x_p^\top R_V y_p|
   &\le \frac{C(1+\eps\sqrt{T_U})}{\ell^{3/2}}\|x_{\mathcal I}\|\|y_{\mathcal I}\|.\label{bremainder}
\end{align}
For the diagonal use $\sum |U_{ii}|\le\sqrt{\ell T_U}$.
For the cross term the Frobenius norm is $\sqrt X=O(\sqrt\ell)$
and the diagonal product costs $T_U\le\sqrt\ell$ by Cauchy--Schwarz.
These proofs bound the sums of the absolute individual products too.
We shall also use
\begin{equation}\label{bsquare}
 \E_{\mathcal I} |x_p^\top V y_p|^2
 \le \frac C{\ell^2}\left(\|x_{\mathcal I}\|^2\|y_{\mathcal I}\|^2+
       (1+T_U)\max_{i\in\mathcal I}|x_i|^2\|y_{\mathcal I}\|^2\right).
\end{equation}
Indeed the cross products have distinct indices and the diagonal
coefficient at one index is bounded by the opposite diagonal plus
$O(\ell^{-1})$ up to an absolute factor.

\paragraph{Proof of Claim 1.}
First consider the diagonal. For surviving $i$ put
$z=I_p^\top Ue_i$ and $b_{\rm proj}=B\one/\ell$, with $\one$ of length two.
From \eqref{uu},
\[
 \Delta U_{ii}=2b_{\rm proj}^\top z+b_{\rm proj}^\top A_pb_{\rm proj}
              -(z+A_pb_{\rm proj})^\top V(z+A_pb_{\rm proj}).
\]
Terms containing $b_{\rm proj}$ cost $O(\ell^{-3/2})$ in absolute mean
and $O(\ell^{-2})$ in second moment, since
$\E_{\mathcal I}\|z\|^2=O(1/\ell)$ for $\mathcal I=S\setminus\{i\}$.
For the remaining quadratic form, in phase A use the ideal mean
and \eqref{bremainder}. The linear correction with $x=Ue_i$ satisfies
\[
 |\E_{\mathcal I} x_p^\top F A_p F x_p|
 \le C(|Y|+Z_U+1)\|x\|^2/\ell^2 .
\]
Indeed the diagonal sum at the opposite endpoint excludes at
most two terms from $Y$, and the cross sum is a restriction of
$U$ with the diagonal deleted. Replacing $F$ by $FB$ inside
the linear correction adds $O(\ell^{-2})$. As
$|Y|+Z_U=O(\sqrt\ell)$ by the phase A bounds and
$\ell\ge\ell_2$, the resulting mean is bounded by
$C(1+\eps\sqrt{T_U})/\ell^{3/2}$. In phase B one may instead
apply \eqref{bcontract} with $\|x\|^2=O(G_S)$, giving the same
bound with $\eps$ replaced by $G_S$. Summing \eqref{bsquare}
over $i$ bounds the sum of the second moments by
$C(1+\eps^2 T_U)/\ell$. On expanding the diagonal squares the
deletions contribute $-2T_U/\ell$, and the linear terms cost at
most $C(\sqrt{T_U}+(\eps+G_S)T_U)/\ell$. Absorbing these errors
proves the diagonal assertion. The hatted calculation is identical.

For $S_8$ the projection in \eqref{uu} can only decrease the sum
of eighth powers of singular values. Indeed left multiplication
by an orthogonal projection decreases each singular value by
the variational principle, and transposition gives the same
conclusion for right multiplication. Before projection, a word
with one update has trace
$-\Tr(V I_p^\top U^9 I_p)$. The ideal mean vanishes by centering,
and \eqref{bcontract} bounds the remainder by
$C(1+\sqrt{T_U})Z_U S_8/\ell^{3/2}$, using
$|(U^9)_{ij}|\le Z_U\sqrt{(U^8)_{ii}(U^8)_{jj}}$.
For a word with $j\ge2$ updates and gap lengths
$a_1',\ldots,a_j'$ summing to $8-j$, put
$m_t=\Tr(I_p^\top |U|^t I_p)$. Cyclicity followed by
H\"older's inequality for the spectral weights gives the bound
\[
 C\prod_{\nu=1}^j m_{2+a_\nu'}
 \le C m_2^{j-(8-j)/6}m_8^{(8-j)/6}\le C'(1+m_8).
\]
Here $\|I_p^\top U^t I_p\|\le m_t$ and $m_2$ is absolutely
bounded. Since $\E m_8=2S_8/\ell$, the asserted multiplier follows.

For the two traces put $K=I_p^\top U^2 I_p$ and
$J_p^*=I_p^\top U^3 I_p$. Expanding \eqref{uu} with $Q_p^2=Q_p$
gives
\begin{align*}
 \Delta Y&=-\Tr(A_pB)-\Tr[V(K-A_pBA_p)],\\
 \Delta X&=-2\Tr(KB)+\Tr(A_pBA_pB)\\
 &\quad-2\Tr[V(J_p^*-KBA_p-A_pBK+A_pBA_pBA_p)]\\
 &\quad+\Tr[(V(K-A_pBA_p))^2].
\end{align*}
In the first line $\E\Tr(A_pB)=2Y/(\ell-1)$ and
$\E\Tr(V_{\rm id} K)=0$. Retain the term linear in $A_p$ in $V-V_{\rm id}$.
Replacing $B$ by the identity there costs $O(1/\ell)$, and
summing distinct pairs gives
\[
 \E\Tr(FA_pFK)=
 \frac{2(YX+\Tr U^3-2\sum_i U_{ii}(U^2)_{ii})}{\ell(\ell-1)}.
\]
All quadratic errors in this line cost $O((1+T_U)/\ell)$ since
$\E\|A_p\|^2\le C(1+T_U)/\ell$ and $\|K\|=O(1)$.
This proves the trace mean bound. For its second moment the
only term without $A_p$ is the ideal contraction with $K$.
Its square has mean $O(\ell^{-2}+\Tr U^4/\ell^2)$ by summing
the cross entries. Use $\Tr U^4\le Z_U^2 X$. These arguments
also apply to the hatted trace.

In the second expansion the first term averages to $-4X/(\ell-1)$.
The ideal contraction with $J_p^*$ has zero mean. Its remainder
costs $O((1+\sqrt{T_U})Z_U/\sqrt\ell)$ by \eqref{bcontract}
since $|(U^3)_{ij}|\le Z_U\sqrt{(U^2)_{ii}(U^2)_{jj}}$.
All remaining terms except $\Tr((FK)^2)$ cost
$O(\eps+\ell^{-1})$ pointwise in phase A. Summing the two
diagonal products and two cross squares gives
\[
 \E\Tr((FK)^2)=\frac{2X^2}{\ell(\ell-1)}
                  +O((1+Z_U^2)/\ell).
\]
Also $\E(\Delta X)^2\le C(1+(Z_U^4+(1+T_U)Z_U^2)/\ell)$.
Indeed the cross squares of $J_p^*$ sum to at most
$\Tr U^6\le Z_U^4 X$, and the diagonal entries are $O(Z_U)$
with coefficients bounded by the opposite diagonal of $U$
plus $O(\ell^{-1})$ up to an absolute factor. Substitution in
$\Delta u_\ell=(\Delta X+2u_\ell)/(\ell-3)$ proves
\eqref{drift} by the phase A bounds.

\paragraph{Proof of Claim 2.}
Write $x=r_i$, $y=Ux$, $a_p=x_p$, $b_p=y_p$ and
$K=I_p^\top U^2 I_p$. First omit the short term in
\eqref{ww}. Expanding the squared
norm after projection gives
\[
 -a_p^\top B a_p-2a_p^\top V(b_p-A_p B a_p)
          +a_p^\top V(K-A_pBA_p)V a_p
\]
for its change. The deletion has mean at most
$-2G/\ell+O(\eps^2/\ell)$ since at most four coordinates are
excluded. The middle contraction with $b_p$ has mean in absolute
value at most $C(1+\sqrt{T_U})Z_U G/\ell^{3/2}$ by centering
and \eqref{bcontract}. In the remaining terms retain only
$\kappa^2 a_p^\top F K F a_p$, at mean cost
$O((\eps+\ell^{-1})G/\ell)$. The diagonal part of this last
form has mean at most $2\kappa^2 GX/[N(N-1)]$.
The cross sum is bounded by $C(1+Z_U^2)G$ before division
by $N(N-1)$, by restricting $U^2$ and removing its diagonal.
Thus the leading upper bound is
$-2G(1-\kappa^2u_\ell)/\ell$. In units of $G/\ell$ the errors,
apart from the additive deletion error, cost
\[
 C\left(\eps+(1+\sqrt{T_U})Z_U/\sqrt\ell+(1+Z_U^2)/\ell\right).
\]
This is $o(d_\ell)$ in phase A and $o(1)$ in phase B, where
$u_\ell=O(G_S)$. For the second moment use
$\E_{\mathcal I}\|a_p\|^4\le C\eps^2G/\ell$ and apply \eqref{bsquare}
to $x,y$, with $\|y\|\le Z_U\sqrt G$.

For an ordinary vertex step the projected short term cancels
the new short term. Only the occurrences of $a_p$ immediately
next to $V$ change, by $-\lambda c_i\one/\ell$.
The extra cost is at most
$C(\|a_p\|+\|b_p\|)/\ell+C/\ell^2$, of mean at most
$C(1+Z_U)\sqrt G/\ell^{3/2}+C/\ell^2$. This gives the asserted
additive terms. The coordinates of $y$ are bounded by
$C\sqrt G$ by the row bound, giving the claimed jump and the
additional $O(\ell^{-2})$ in the second moment.

\paragraph{Proof of Claim 3.}
Allowed coordinates of every outer column in \eqref{ee} are
$O(\eps+\ell^{-1})$. Telescoping both columns and the coefficient
shows that the normalized jump is at most an absolute multiple
of the sum of the norms of the four selected outer columns.
Here we use the entry bounds on $U-\widehat U$ and
$w_i-\widehat w_i$. In phase A the ideal mean identity and
\eqref{bcontract} bound the sum of absolute means after division
by $B_A$ by $O(n^{\eta/2-.38a})$. By \eqref{bsquare} the
unnormalized second moment is $O(\ell^{-2})$, since
$n^\eta(\eps+\ell^{-1})^2=o(1)$. The normalized sum is
$O(n^{-.76a})$.

In phase B put $m=(G_V+\ell^{-1})^{1/2}$. Each allowed outer
column has norm $O(m)$ and the difference of corresponding
columns has norm $O(\sqrt\ell B_B)$. Thus the normalized second
moments sum to $O(\sum_\ell m^2/\ell)$ by the jump estimate.
For the difference of the two ideal means, each deleted sum is
bounded and its change is $O(B_B)$. The restricted inner product
changes by $O(\sqrt\ell B_B m)$. The ideal formula therefore costs
$O(B_B/\ell^2)$. For the remaining difference use
\eqref{bcontract} on each outer difference, at cost
$O((1+n^{\eta/2})mB_B/\ell)$. The coefficient difference costs
$O(B_Bm^2/\ell)$ by Cauchy--Schwarz. Dividing by $B_B$ and summing
gives a power saving since $\eta<r/100$ and $\ell\ge\ell_3$.
This proves the last claim and the proposition.
\end{proof}

\section{Spectral data for the last step}\label{spectral}

At completion the two precisions at $h_*$ are positive. Thus the
graph $G$ of Proposition~\ref{boundaryprop} satisfies
$\|A_G|_{\one^\perp}\|<s+e/20$. To state the other properties
needed for repair, fix an orthonormal eigenbasis $v_2,\ldots,v_n$
of $A_G$ on $\one^\perp$, with eigenvalues $\lambda_i$.
For $\sigma\in\{1,-1\}$ write $x_i^\sigma=s-\sigma\lambda_i$
for the signed slack of mode $i$, and set $w_0=n^{-2/3+100a}$.
All spectral sums below are over $2\le i\le n$.

\begin{lemma}[Local mass and typical edges]\label{mass}
For the graph produced by Proposition~\ref{boundaryprop},
at every vertex $p$ and for each of the two signs we have
\[
 \sum_{x_i^\sigma\le w}|v_i(p)|^2\le n^{o(1)}w^{3/2}
              \qquad(2e\le w\le 2d).
\]
For each sign choose a cutoff $w_\sigma\in[w_0,2w_0]$ different
from every $x_i^\sigma$. Put
$R_B^\sigma=\sum_{x_i^\sigma\ge w_\sigma}v_iv_i^\top/x_i^\sigma$.
Then $\Tr((R_B^\sigma)^2)\le n^{1+o(1)}/\sqrt{w_0}$.
An oriented edge is an ordered pair of adjacent vertices.
Except for a fraction at most $n^{-.1+o(1)}$ of the oriented edges,
for both signs the $2\times2$ block of $R_B^\sigma$ on the
endpoints is within $n^{-.024}$ entrywise of
\[
       P_\sigma=\frac{h_c}{1-h_c^2}
         \begin{pmatrix}1&\sigma h_c\\ \sigma h_c&1\end{pmatrix},
                       \qquad h_c=q^{-1/2}.
\]
The exceptional set can depend on the two cutoffs.
\end{lemma}
\begin{proof}
The two main steps are a difference of diagonal resolvents,
which bounds spectral mass, and an estimate of the contribution
of the last matching at typical vertices. This follows the approach
of \ot{Lemmas 8.1 and 8.2}.

\paragraph{A difference of resolvents.}
Fix the completed matching and vary $h$ in the primary interval.
By the coefficient estimate of \ot{Lemma 4.4} we have
$\|\bp_0\|=O((1+L)^3)$ and
$\|\partial_h\bp_0\|=O((1+L)^4/h)$. Positivity at the closest
primary suffices throughout the interval by monotonicity of $M$.
The inverse in Lemma~\ref{smooth} has norm at most two.
Differentiating its aggregate formula, using
$(X^{-1})'=-X^{-1}X'X^{-1}$ for a differentiable invertible
matrix $X$, gives
$\|\partial_h(m_h\bp_{\rm fin})\|\le n^{o(1)}$.

For $2e\le w$ below a sufficiently small absolute constant take
the first primary gap at least $w$ and its successor, in increasing
order. Call these gaps $y_1,y_2$ and their parameters $h_1,h_2$.
Both gaps are comparable to $w$ and $y_2-y_1\gtrsim w$.
The identity for $z(h)-s$ gives $|h_2-h_1|=O(\sqrt w)$.
For a vertex $p$ the diagonal resolvent difference divided by
$y_2-y_1$ equals
\[
 \sum_{i=2}^n \frac{|v_i(p)|^2}
 {(x_i^\sigma+y_1)(x_i^\sigma+y_2)}
 \le \frac{n^{o(1)}\sqrt w+O(B_B)}{y_2-y_1}
 \le n^{o(1)}/\sqrt w .
\]
The first inequality uses \eqref{comp} and the derivative estimate.
Both denominators are positive. Each summand with $x_i^\sigma\le w$
is at least a constant times $|v_i(p)|^2/w^2$. This proves the
mass estimate for small $w$, and total mass at most one suffices
for larger $w$.

Summing over dyadic intervals $u\le x_i^\sigma<2u$ starting at
$u=w_\sigma$ bounds each diagonal of $(R_B^\sigma)^2$ by
$n^{o(1)}\sum_u u^{-1/2}=n^{o(1)}/\sqrt{w_0}$.
For a primary gap $y\asymp w_0$ compare the bulk operator with
the resolvent on $\one^\perp$ at $s+y$. On the bulk the scalar
difference is bounded by $y/(x_i^\sigma)^2$, and on the omitted
space the reciprocal is $O(1/w_0)$. By the two diagonal estimates
and Cauchy--Schwarz the entrywise difference is at most
$n^{o(1)}\sqrt{w_0}$.

\paragraph{Blocks at the ends of edges.}
Use the comparison primary point from the preceding paragraph
for each sign. Mark a vertex if, at the separation stop, an actual
nonbacktracking walk of length between one and
$\lfloor .08R\rfloor+2$ starts and ends there. The counting argument in
Lemma~\ref{paths} bounds their number by $n^{.08+o(1)}$.
For an old edge with unmarked endpoints the only actual
nonbacktracking walk of length at most $\lfloor .08R\rfloor+1$
between its endpoints is that edge. An alternative would give
a nonempty return by appending the edge and cancelling a possible
reversal. The same marking excludes short diagonal returns.
Longer terms have total weight $n^{-.04+o(1)}$ by the bounded
multiplicity at each length.

To bound virtual walks between fixed vertices, mark the first
virtual step, say step $r$ in a walk of length $j$. Its incoming
weight at each possible arrival stub is at most $dq^{r-1}/\ell_0$.
Subsequent transitions on arrival stubs have column sum $q$,
and at most $d$ stubs correspond to the final vertex.
This gives at most $jd^2q^{j-1}/\ell_0$ after summing over $r$.
Projection away from constants removes $dq^{j-1}/n$ at length
$j\ge1$ and $1/n$ at length zero. The weighted total of both
errors is at most $n^{o(1)}q^{L/2}(\ell_0^{-1}+n^{-1})$.
Thus the terms of lengths zero and one give the leading block
$m_h(I+\sigma hF)$ of $m_h\bp_0$.

Let $b_p=V_0^\top\bp_0e_p$, using the isometry in
Lemma~\ref{smooth}. Then
\[
  \sum_{p=1}^n\|b_p\|^2
     \le(\ell_0-1)\|\bp_0\|^2\le \ell_0 n^{o(1)}.
\]
At most $n^{.03+o(1)}\ell_0=O(n^{.8})$ vertices have
$\|b_p\|^2>n^{-.03}$. If neither endpoint belongs to this
exceptional set, every entry of the correction to the block
is $O(n^{-.03})$ by the aggregate formula in
Lemma~\ref{smooth}. Exclude vertices marked for either sign. Regularity transfers a vertex fraction to
at most twice that fraction of oriented edges, and only
$\ell_0/2$ edges were added after separation. Finally,
$|h-h_c|=O(\sqrt{w_0})$ at the comparison point and
$m_h$ has bounded derivative there. Combining these estimates
with \eqref{comp} and the bulk comparison proves the assertion.
\end{proof}

\section{Switching at both spectral edges}\label{repairsec}

\begin{proposition}[Deterministic repair with optional vertex insertion]\label{repair}
Suppose $d=n^{o(1)}$ along a sequence of admissible pairs with
$n\to\infty$. Let $G$ be a simple $d$-regular graph of order $n$
satisfying $\|A_G|_{\one^\perp}\|<s+e/20$ and the conclusions of
Lemma~\ref{mass}. A single deterministic algorithm eventually
constructs a simple $d$-regular graph satisfying \eqref{goal}
on the same vertex set. If $d$ is even, it can instead construct
such a graph on $n+1$ vertices. Both options have a polynomial
bit bound with an absolute exponent. All input scales are
computed at order $n$.
\end{proposition}

\begin{proof}
We use the switches and the spectral bias of \ot{Theorem 8.3}.
Our first claim is that the ideal contribution of the switches
gives a positive margin at both spectral edges. Our second claim
is that all errors, including the contribution of an optional
new vertex, can be made smaller than this margin by minimizing
one sum of squares. Each summand after expansion involves at most
two random choices, so the minimization needed at each step is a
conditional expectation over at most two choices.

\paragraph{The update on the old vertex space.}
Set
\[
 M_s=\lceil n^{1/3+10a}\rceil,\quad J_T=\lceil n^{2a}\rceil,\quad
 K_\sigma=\frac1{d-2}
 \begin{pmatrix}-s&\sigma d\\ \sigma d&-s\end{pmatrix}.
\]
Here $J_T$ is a scalar chosen in advance, independent of the
dimensions of the near eigenspaces. Choose $t_\sigma\in[2e,3e]$
and $w_\sigma\in[w_0,2w_0]$ avoiding the signed slacks.
Let $E_\sigma$ be the span of the modes with $x_i^\sigma<w_\sigma$
and put $T_\sigma=\{i:x_i^\sigma<t_\sigma\}$. The bulk is spanned by
those $v_i$ for which $x_i^\sigma\ge w_\sigma$. Write $P_E$ for the orthogonal
projection onto $E_\sigma$, with the dependence on $\sigma$
understood.

For two oriented edges $\gamma=(u,v)$ and $\gamma'=(x,y)$ let
\[
 \sw_{\gamma\gamma'}=[e_u-e_x,e_v-e_y],
 \qquad z_i(\gamma)=(v_i(u),v_i(v))^\top .
\]
A switch replaces $uv,xy$ by $uy,xv$. Require four distinct
vertices and two absent new edges. For $M_s$ vertex-disjoint
valid switches concatenate the two-column matrices into $\sw$.
The change in $sI-\sigma A_G$ is the sum of their updates
$\sw_{\gamma\gamma'}(\sigma F)\sw_{\gamma\gamma'}^\top$.

For the insertion option also delete $d/2$ disjoint old edges,
disjoint from the switches, and join all their endpoints to one
new vertex. This preserves simplicity and degree $d$. Let $Z_+$ be
the $n$-by-$d$ matrix of their coordinate columns in paired order,
$F_d$ the direct sum of $d/2$ copies of $F$, and
$\Pi_n=I-\one\one^\top/n$ on the old vertices.
We claim that the extra update on the old space $\one^\perp$ is
\begin{equation}\label{star}
 (\Pi_n Z_+)C_{\sigma,+}(\Pi_n Z_+)^\top,\qquad
 C_{\sigma,+}=\sigma F_d-\frac{\one\one^\top}{\beta_\sigma},
 \qquad \beta_\sigma=\frac{ns+\sigma d}{n+1}.
\end{equation}
Indeed every vector orthogonal to constants on the new graph
has a unique expression
$(y,t)-t\one/(n+1)$ with $y\perp\one$ on the old graph.
The difference of the last coordinate and the mean of the old
coordinates determines $t$. Centering subtracts
$(s-\sigma d)t^2/(n+1)$ from the quadratic form at $(y,t)$
by regularity. In addition to the switched form at $y$ there remains
\[
 \sigma y^\top Z_+F_dZ_+^\top y
   -2\sigma t\,y^\top Z_+\one+\beta_\sigma t^2 .
\]
Since $\beta_\sigma>0$, completing the square proves \eqref{star}
and preserves equivalence of the two strict positivity tests.

\paragraph{The reduced test.}
Let $\mathcal L$ be $\sw$ with $\Pi_n Z_+$ appended in the
insertion option. Let $C_\sigma$ have a diagonal block $\sigma F$
for each switch and, if needed, the block $C_{\sigma,+}$.
In either option the precision on the old space changes by
$\mathcal L C_\sigma\mathcal L^\top$. Define
\[
 S_B=C_\sigma^{-1}+\mathcal L^\top R_B^\sigma\mathcal L .
\]
For its ideal value $D_\sigma$ put one block
\[
 \sigma F+2P_\sigma=(sI+\sigma d F)/(d-2)=K_\sigma^{-1}
\]
on each switch. These blocks and their inverses have norm at
most $3+2\sqrt2$ and one eigenvalue of each sign. If a vertex
is added, append the block
\[
 D_{\sigma,+}=C_{\sigma,+}^{-1}+(\sqrt q I-\sigma F_d)^{-1}.
\]
The second term here is the direct sum of the endpoint blocks
$P_\sigma$. We claim that $D_\sigma$ and $C_\sigma^{-1}$ have
the same inertia and that $\|D_\sigma^{-1}\|=O(\sqrt d)$.

For the extra block diagonalize $F_d$ and $\one\one^\top$
simultaneously. Let $c$ and $p$ be the eigenvalues of
$C_{\sigma,+}$ and $(\sqrt q I-\sigma F_d)^{-1}$ on a common
eigenline. On constants $c=\sigma-d/\beta_\sigma<0$ eventually
and
\[
  1+cp=\frac{\sqrt q-d/\beta_\sigma}{\sqrt q-\sigma}.
\]
On the orthogonal complement, if $F_d$ acts by $f=\pm1$, then
$c=\sigma f$ and $1+cp=\sqrt q/(\sqrt q-\sigma f)$.
Both expressions are bounded below by an absolute positive constant
for large $n$, since $d\ge4$ in this option and
$d/(\beta_\sigma\sqrt q)=d/(2q)+o(1)\le2/3+o(1)$.
Thus $c^{-1}+p$ has the sign of $c$ and
$|c/(1+cp)|=O(\sqrt d)$, proving the claim.

Write $\mathcal L_E,\mathcal L_B$ for the near and bulk
coordinates of $\mathcal L$ and $D_E,D_B$ for the corresponding
diagonals of slacks. We will ensure
\begin{equation}\label{bulkerror}
  \|S_B-D_\sigma\|=o(en/M_s).
\end{equation}
As $en/M_s=n^{-9a+o(1)}$, this preserves the inertia of $D_\sigma$
by the inverse norm bound. Then the required test is exactly
\begin{equation}\label{near}
 D_E+\mathcal L_E S_B^{-1}\mathcal L_E^\top\succ0 .
\end{equation}
Indeed eliminate the last block of
\[
 \begin{pmatrix}
   D_E&0&\mathcal L_E\\
   0&D_B&\mathcal L_B\\
   \mathcal L_E^\top&\mathcal L_B^\top&-C_\sigma^{-1}
 \end{pmatrix}
\]
to get the updated form. Eliminating $D_B\succ0$ first and then
$-S_B$ gives \eqref{near}. The pivot blocks $-S_B$ and $-C_\sigma^{-1}$ have
identical inertia, so the equivalence follows by congruence.

\paragraph{A positive expected correction.}
We first consider switches alone. For an ordered pair of
independent uniform oriented edges $(\gamma,\gamma')$, including
pairs that would be invalid switches, introduce the density
\begin{equation}\label{tilt}
 1-\frac{2n}{J_T}\sum_{\tau=\pm1}\sum_{i\in T_\tau}
                   z_i(\gamma)^\top K_\tau z_i(\gamma').
\end{equation}
The perturbation is $O(n^{1+o(1)}e^{3/2}/J_T)
=n^{-.5a+o(1)}$ by the mass bound and has zero mean conditional
on either edge. For the ideal one-switch near correction
$H_{\rm near}=\sw_{E,\gamma\gamma'}K_\sigma
\sw_{E,\gamma\gamma'}^\top$ the expectation is diagonal.
Here the subscript $E$ denotes the coordinates in $E_\sigma$.
Indeed $\E z_i(\gamma)z_k(\gamma)^\top=\delta_{ik}\Sigma_i/n$ under a uniform
edge, with $\delta_{ik}$ the Kronecker delta and $\Sigma_i=I+(\lambda_i/d)F$. Expanding \eqref{tilt}
gives the diagonal
\[
 -\frac{4x_i^\sigma}{(d-2)n}
 +\frac{4\mathbf 1_{\{i\in T_\sigma\}}}{J_T n}
             \Tr(K_\sigma \Sigma_i K_\sigma \Sigma_i).
\]
To see the factor four, the two terms involving only one edge
are unchanged by the conditional mean property. Each of the two
cross terms contracts with the bias to give
$2\Tr(K_\sigma \Sigma_i K_\sigma \Sigma_i)/(J_T n)$ on the target.
The opposite sign has disjoint target indices. As
$\det K_\sigma=-1$, the trace equals
$4(x_i^\sigma)^2/(d-2)^2+2(1-\lambda_i^2/d^2)$,
bounded below by $1/9$ on the target for large $n$
because $s/d\le2\sqrt2/3$. The gain $M_s/(J_T n)$ exceeds
$e$ by a factor $n^{7a+o(1)}$. Outside the target the slack
is at least $2e$ and retains a fraction $1-o(1)$.
It follows that $D_E$ plus the sum of the $M_s$ expected
ideal switch corrections is at least $eI$.

\paragraph{The errors that must be controlled.}
Use a rational test, described below, to retain a set
$\mathcal G$ of oriented edges containing all those that meet the
$n^{-.024}$ bound for both signs. Every retained block has
error $O(n^{-.02})$. Condition \eqref{tilt} on
$(\gamma,\gamma')\in\mathcal G^2$ and approximate the resulting
law in total variation to within $n^{-4}$ by a rational law on
this set with
point masses $O((dn)^{-2})$. The discarded mass is at most
$n^{-.1+o(1)}$. For a single pair the local mass bound gives
$\|\sw_{E,\gamma\gamma'}\|_F^2+\|H_{\rm near}\|_F
\le n^{o(1)}w_0^{3/2}$. Thus the change in the total mean is
$o(e)$ by the first row of the following table.

Make $M_s$ independent draws from the rational law. In the insertion
option independently draw the extra $d/2$ oriented edges uniformly
from $\mathcal G$. The total number of oriented edge positions is
$m_{\rm pos}=2M_s$ or $2M_s+d/2=O(M_s)$, respectively.
Only switch draws contribute to the two matrices
\[
 H_\sigma=P_E\sw_{\gamma\gamma'}K_\sigma
             \sw_{\gamma\gamma'}^\top P_E,\qquad
 L_\sigma=P_E\sw_{\gamma\gamma'}\sw_{\gamma\gamma'}^\top P_E.
\]
On $E_\sigma$ these give the ideal correction and the Gram
matrix for one switch. Rows two and three of the table are
root mean square estimates.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Error divided by its required scale & Upper bound\\
\midrule
$M_s n^{-.1+o(1)} w_0^{3/2}/e$ & $n^{-.1+159a+o(1)}$\\
$\sqrt{M_s}\,n^{o(1)}w_0^{3/2}/e$ & $n^{-1/6+154a+o(1)}$\\
$\big(M_s n^{o(1)}/(\sqrt n w_0^{1/4})\big)/(en/M_s)$
 & $n^{-6a+o(1)}$\\
$n^{-.02}/(en/M_s)$ & $n^{-.02+9a+o(1)}$\\
$dM_s^2/n$ & $n^{-1/3+20a+o(1)}$\\
\bottomrule
\end{tabular}
\end{center}
For the second row, the centered sums of $H_\sigma$ and $L_\sigma$ have squared Frobenius expectation
at most $M_s n^{o(1)}w_0^3$ since the cross terms vanish.
The uncentered sum of the $L_\sigma$ has expectation at most
$O(M_s/n)I$, since each endpoint is uniform under the original
product law and the density is bounded. For the third row, entries
joining different edge slots, including those within one draw,
have second moment $O(\Tr((R_B^\sigma)^2)/n^2)$ by bounded
joint density. There are $O(M_s^2)$ such entries. The fourth
row bounds the within-edge block error in operator norm.
The last row bounds coincidences and attempted insertions of
existing edges.
For this last bound, two independent uniform endpoints agree
with probability $1/n$ and are adjacent with probability $d/n$.
A union bound over different edge positions is valid by bounded
density. All five exponents in the table are negative.

\paragraph{A potential with pairwise interactions.}
Count invalid switch draws and unordered pairs of distinct draws
sharing a vertex. An extra edge, if present, counts as one draw.
To this nonnegative integer add, for each sign, the two quantities
\[
 \frac{\|\sum_{j=1}^{M_s}(H_{\sigma,j}-\E H_{\sigma,j})\|_F^2
       +\|\sum_{j=1}^{M_s}(L_{\sigma,j}-\E L_{\sigma,j})\|_F^2}{e^2},
 \qquad
 \frac{\sum_{k\ne l}\|R_B^\sigma[\gamma_k,\gamma_l]\|_F^2}{(en/M_s)^2}.
\]
Here $j$ runs over switch draws and $\gamma_1,\ldots,
\gamma_{m_{\rm pos}}$ list all oriented edge positions, including
the extra edges. The indicated block uses the two endpoint lists
as row and column indices. The means are the one-switch means
under the rational law, fixed throughout the selection.
The table gives expected total $o(1)$.

If the potential is $o(1)$ then all moves are valid, as the
integer count must vanish. The two centered sums have norm $o(e)$.
Writing $\sw_E$ for the near coordinates of the switch columns alone,
we have $\|\sw_E\sw_E^\top\|=O(M_s/n)$ since $e=o(M_s/n)$.
The off-block error in the endpoint matrix is $o(en/M_s)$ in
Frobenius norm. Within-edge errors are block diagonal and their
operator norm is $O(n^{-.02})=o(en/M_s)$. Replacing pairs of
endpoint columns by differences multiplies these operator errors
by at most two. Projecting the extra columns away from constants
has no effect on $R_B^\sigma$. This proves \eqref{bulkerror}.

The extra block, if present, contributes only $o(e)$ to the
ideal test. Indeed
$\|P_E Z_+\|_F^2\le d n^{o(1)}w_0^{3/2}$ by the mass bound,
and $\|D_{\sigma,+}^{-1}\|=O(\sqrt d)$. We also have
\[
 \|\mathcal L_E D_\sigma^{-1}\|^2
 \le O(M_s/n)+O(d^2 n^{o(1)} w_0^{3/2})=O(M_s/n).
\]
For $J_B=S_B-D_\sigma$ we have $\|D_\sigma^{-1}J_B\|=o(1)$.
The identity
\[
 S_B^{-1}-D_\sigma^{-1}
 =-D_\sigma^{-1}J_B(I+D_\sigma^{-1}J_B)^{-1}D_\sigma^{-1}
\]
therefore bounds the change in the near test by
$O(M_s/n)o(en/M_s)=o(e)$. The expected margin survives all
errors for both signs. This proves \eqref{near}.

\paragraph{Rational implementation.}
We describe how to make the potential small without computing an
eigenbasis. Choose the four cutoffs in signed eigenvalue coordinates
$z=\sigma\lambda$, so that the corresponding slacks are $s-z$.
Inside the middle half of each allowed interval choose $2n+1$
rational centers with disjoint closed neighborhoods of radius
$n^{-3}$. This is possible since even the shortest interval has
length $e\gg n^{-2}$. Approximate $s,e,w_0$ within $n^{-30}$ to
place the centers strictly inside. At most $n$ neighborhoods meet
the spectrum. Find an empty one by rational inertia at both ends,
rejecting singular endpoints. Inertia can be computed by symmetric
elimination with a nonzero diagonal pivot when possible, or a
nonsingular two-by-two off-diagonal pivot if the diagonal is zero.
The remaining zero matrix contributes only nullity. Schur complement
entries are ratios of bordered minors to pivot-block determinants,
so this takes polynomial bit time.

For a chosen center $c_{\rm gap}$ in signed eigenvalue coordinates and
$N=n^5$, define
\[
 \mathcal F_{c_{\rm gap}}(z)=
 \frac{(4n+c_{\rm gap}-z)^N}{(4n+c_{\rm gap}-z)^N+(4n-c_{\rm gap}+z)^N}.
\]
The two bases are positive on $[-d,d]$ for large $n$. On the
spectrum the error in approximating $\mathbf 1_{\{z<c_{\rm gap}\}}$ is
at most $\exp(-N n^{-3}/(2n))=\exp(-n/2)$, by
$(1-u)/(1+u)\le\exp(-2u)$ for $0\le u<1$.
Use $1-\mathcal F_{c_{\rm gap}}$ for the target and near projectors at their
respective cutoffs. For the bulk operator use
\[
 \mathcal F_{c_{\rm gap}}(z)\frac{\widetilde s-z}{(\widetilde s-z)^2+n^{-24}},
       \qquad |\widetilde s-s|\le n^{-30}.
\]
On the included side $\widetilde s-z\ge n^{-1}$, so the
regularization error is at most $n^{-21}$ and moving $s$
costs $O(n^{-28})$. On the other side the rational factor is
bounded by $n^{12}$. Evaluate each function on $\sigma A_G$ and
project away the constant vector. By the spectral theorem the
operator errors are below $n^{-16}$.

Use a rational entry tolerance between $n^{-.022}$ and
$2n^{-.022}$, with the entries of $P_\sigma$ evaluated to
$n^{-30}$ accuracy. This gives the stated set $\mathcal G$.
Each inner sum over a target set in \eqref{tilt} is a linear
combination of four entries of its projector. Thus the density
error is $O(n^{-15})$ when the entries of $K_\sigma$ are
approximated to $n^{-30}$ as well. The approximating density
is positive. Restricting it to $\mathcal G^2$ and normalizing
exactly gives the claimed rational law, since the normalizing
mass tends to one.

Evaluate the potential with these rational matrices and a
positive rational approximation to $e$ within $n^{-30}$.
Each per-draw matrix has Frobenius error $O(n^{-16})$, by
boundedness of $K_\sigma$ and the two columns of $\sw_{\gamma\gamma'}$.
Centering doubles this bound at most. Thus the square roots of
the two normalized sums of squares change by $o(1)$, uniformly
in the draws. Indeed the unnormalized errors are
$O(M_s n^{-16})$ by the triangle inequality and by counting
$O(M_s^2)$ cross entries. The scale change has relative error
$O(n^{-29})$, and even the crude bounds $M_s<n$,
$\|R_B^\sigma\|\le n$ and $e^{-1}<n$ suffice.
The rational potential still has expectation $o(1)$, and making
it $o(1)$ makes the exact potential $o(1)$ as well.

After expanding the squares, each summand depends on at most
two draws. Fix the draws in order, at each step choosing an outcome
minimizing the conditional expectation of the rational potential.
Averaging shows that this expectation cannot increase. Every step
can be performed by enumerating at most two free outcomes per
summand, each with at most $(dn)^2$ possibilities. The final
potential is $o(1)$, which proves the simultaneous strict spectral
bounds. The final check \eqref{check} uses the output order.
\end{proof}

\section{Uniform parameters and bit complexity}\label{assembly}

\begin{proof}[Proof of Proposition~\ref{inc}]
For an odd target order use the preceding even order and select
the insertion option. For an even target order use that order
itself. In the rest of this proof $n$ is the starting order.
This change preserves \eqref{slow} and the polynomial bit bound.
The initial induction in Section~\ref{close}, followed by
Proposition~\ref{cleanup}, gives the separated state.
Proposition~\ref{boundaryprop} completes the pairing. At $h_*$
we now have $M=z(h_*)I-\sigma A_G\succ0$ for both signs, whence
$\|A_G|_{\one^\perp}\|<s+e/20$. The comparison \eqref{comp}
gives the remaining hypotheses of Proposition~\ref{repair}
by Lemma~\ref{mass}. It remains to verify that a single finite
program implements these steps.

\paragraph{Order of choices.}
Choose the structural cutoff, $a$, the taper and the boundary
moment of order eight first. The initial bounds on the scaled
rows and the fixed enlargements for exceptional steps are
absolute. Thus the constants multiplying $1/\ell$ in
Section~\ref{boundary} can be fixed before $g=r$ is chosen.
Take $g=r$ as in that section, then choose $\theta<g$ small
enough for the trace and reciprocal estimates. Choose the loss
exponent for the boundary diagonal sums below $r/100$. Use
a loss less than a tenth of that exponent at the end of cleanup
and a quarter of the cleanup loss on entry to cleanup.
The improvement in the proof of Lemma~\ref{low} gives the
last requirement. Choose $\rho$ within the cleanup margins.
Fix the even order of Lemma~\ref{moment} as in Section~\ref{close}.
For each scalar family use a sufficiently small positive
exponent for the reduction of its scale, followed by a
sufficiently large even order. The preliminary structural loss
used after \eqref{int} and in Lemma~\ref{low} can be made
smaller than all the resulting margins. Every exponent can
be rational. These choices are absolute since the strict gaps
are independent of the sequence in \eqref{slow}.

\paragraph{Bit operations.}
Use fixed tie breaking. On a failed precondition, such as
an empty candidate set or a singular required inverse, the program
can return failure. All such failures are excluded eventually
along each sequence in \eqref{slow}.
\begin{enumerate}
\item Compute the integer powers and rounded lengths by integer
power comparisons after clearing the fixed rational exponents.
In particular comparisons with a rational multiple of $\log_q n$
reduce to comparing integer powers of $q$ and $n$.
Use dyadic approximations of relative error at most $n^{-30}$
for positive nonintegral scales, keeping $O(\log n)$ bits for
each, and a common rational step in each group of equally spaced
auxiliaries. The primary grid may be terminated by comparing
powers exactly before rounding. All strict power margins survive
these replacements. Evaluate the comparator recurrences, including
$\omega_\ell$, exactly from the chosen rational initial data.
A compactly
supported taper with the required finite smoothness is obtained
by rescaling an integral of $t^j(1-t)^j$ on a transition interval
for a fixed large integer $j$.

\item We detail the counting step because a decision algorithm for
a colorful embedding would not by itself compute our statistics.
Following the color-coding method of \cite[Section 6]{AYZ}
and the pairing weights of \ot{Lemma 4.2}, take for a pattern
on $k$ vertices a family of maps to $k$ colors which is injective
on each $k$-set for at least one map. For $k=1$ the constant
coloring suffices. For $k\ge2$, by
\cite[Section 4.4, Theorem 3(iii)]{NSS} the size is at most
$\exp(k)k^{O(\log k)}\log n$ and construction costs this bound
times $n^{O(1)}$. Here $k\le20J\le18\log_2 n$.

For each coloring and each choice of stub numbers at the pattern
incidences, root a spanning tree of the pattern. Make a bag for
each vertex containing it and its parent, then add both ends of
each extra edge to every bag. Each bag has at most $42$ vertices.
Bags containing any given vertex form a connected subtree and
every edge has a bag containing both ends. Assign it to one such
bag. The number of choices of stub numbers, including possible
endpoint flags, is at most $d^{40J+2}\le d^2 n^{72}$ since
$d\le q^2$. Require distinct numbers at any one vertex.

For a subtree record the image of the root bag, the set of
colors used in the subtree and the number of pending edges
assigned within it. Check prescribed stub pairs in their assigned
bags, rejecting incompatible pairs and checking any survival flags
at their vertices. Merge child tables one at a time. Require
agreement on shared vertices and intersection of the two color
sets exactly in the colors of those vertices. All images within
a bag must have distinct colors. This rule enforces injectivity
across the two parts. Add pending counts, multiply counts of
assignments and sum over compatible states. By induction each
colorful assignment is counted once for that coloring and choice
of stub numbers. At the root multiply each count by the rational
weight for its pending count and sum. The bag maps, color sets
and pending counts have at most $n^{42}2^k(20J+1)$ possibilities
per bag. A polynomial number of such operations suffices, with
absolute exponents. Counts and individual weights have
$O(\log^2 n)$ bits, since they involve $O(\log n)$ choices or
factors of polynomial size. The inflation factors may use an
absolute integer constant in the upper bounds for exclusions.

\item There are at most $dn/2$ steps, $(dn)^2$ candidate pairs
per step, $O(\log n)$ spectral parameters and at most
$(n+(dn)^2)^2$ ordered output label pairs. All powers in the
statistics are fixed. Compute $P$ by the linear recurrence in
the path expansion in Section~\ref{setup}, of
length $O(\log n)$, and recompute inverses from the current
rational data. For a matrix $J_0'$ invertible on the contrast
space in dimension $k$ and preserving it, the extended inverse is
\[
 (\Pi_k J_0'\Pi_k+\one\one^\top/k)^{-1}-\one\one^\top/k,
 \qquad \Pi_k=I-\one\one^\top/k.
\]
This avoids irrational basis choices. Use \eqref{aggregate}
for the continued reference. Clearing denominators and bounding
minors gives polynomial bit lengths for each static inverse.
The path recurrence uses a common denominator raised to at most
its length. The discount at a step uses the ratio of the mean
of the next undiscounted statistic to the current undiscounted
statistic. Products over the history and sums over candidates
therefore have polynomial bit length, as in \ot{Section 9}.
No recursive inversion of expanded earlier fractions is needed.
The scaled phase A data use only additional rational factors $h$
and $1/h$.
\item For repair, integer powers of a rational matrix with a common
denominator use at most $O(N(\log n+B_{\rm in}))$ bits per entry at
exponent $N$ when the integer numerators and common denominator
have at most $B_{\rm in}$ bits. This follows by bounding each matrix
product by the dimension times the largest entry product.
Here $N=n^5$ and $B_{\rm in}=O(\log n)$ for the filter inputs.
For instance, all cutoff centers and the approximations to the
real parameters can be taken on a dyadic mesh finer than
$n^{-32}$ with $O(\log n)$ bits.
Each filter requires only a fixed number of additional inversions
and products. Use a common denominator for all probabilities,
obtained by multiplying polynomially many polynomial-bit
denominators. In the conditional expectations each term has at
most two probabilities from the draws still free, and the fixed
centering means are computed once. Thus the rational numbers
have polynomial bit lengths throughout. All summations and loops
have absolute polynomial bounds.
\end{enumerate}

These bounds give one exponent $b_{\rm time}$ after absorbing
fixed factors. The threshold along a sequence may depend on that
sequence. The deduction at the start of the paper removes this
dependence without assigning a numerical value to $\ord$.
\end{proof}

\end{document}